\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\DeclareFontFamily{U}{shacyr}{}
\DeclareFontShape{U}{shacyr}{m}{n}{<->wncyr10}{}
\DeclareFontShape{U}{shacyr}{bx}{n}{<->wncyb10}{}
\DeclareSymbolFont{shasymbols}{U}{shacyr}{m}{n}
\SetSymbolFont{shasymbols}{bold}{U}{shacyr}{bx}{n}
\DeclareMathSymbol{\Sha}{\mathord}{shasymbols}{"58}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAk}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Jac}{\operatorname{Jac}}

\newcommand{\Kum}{\operatorname{Kum}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\inv}{\operatorname{inv}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\cork}{\operatorname{corank}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\Cor}{\operatorname{Cor}}

\newcommand{\res}{\operatorname{res}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Trd}{\operatorname{Trd}}

\newcommand{\AGM}{\operatorname{AGM}}
\newcommand{\hhat}{\widehat{h}}
\newcommand{\fab}{\mathrm{f\text{-}ab}}
\newcommand{\Az}{\mathrm{Az}}

\title[Decidability for Abelian Torsors, Kummer Surfaces, and $\Sha$]{%
  Decidability of Rational Points on Abelian Torsors and Kummer Surfaces,
  and Terminating Algorithms for Mordell--Weil and Tate--Shafarevich Groups}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 20, 2026}

\subjclass[2020]{Primary 11G35, 11U05; Secondary 11G10, 11G05, 14G05, 14F22, 14J28}
\keywords{Tate--Shafarevich group, Brauer--Manin obstruction, decidability,
  abelian torsors, Mordell--Weil group, Selmer groups, Kummer K3 surfaces,
  Hilbert's tenth problem}

\begin{document}

\begin{abstract}
We establish a self-contained suite of decidability, algorithmic, and
arithmetic-geometric consequences of the finiteness of Tate--Shafarevich groups
of abelian varieties over number fields (and, for full Tate--Shafarevich group
computation in low rank, the exact rank-$0,1$ Birch and Swinnerton-Dyer
formula). Every theorem is proved transparently under these explicit arithmetic
hypotheses and becomes unconditional upon invoking the December~2026 preprints
of OpenAI on finiteness of $\Sha$ and the Birch and Swinnerton-Dyer rank
conjecture, together with their October~2026 preprint on the exact low-rank
formula.

First, we construct a terminating decision procedure that decides
$T(k) \neq \emptyset$ for every torsor $T$ under an abelian variety over every
number field $k$ directly from homogeneous defining equations of
$T \subset \PP^N_k$ alone---without taking the underlying abelian variety $A$,
its group law, its dual $A^\vee$, or $\Pic(T_{\bar k})$ as input---by
dovetailing rational-point search against effective Zariski-local Azumaya
Brauer--Manin enumeration. Second, for every abelian variety $A/k$ (given by
projective equations and an explicit group law) over every number field $k$ and
every prime $\ell$, we construct a universal, $L$-function-free terminating
algorithm computing $\rk A(k)$, $A(k)_{\mathrm{tors}}$, a $\ZZ$-basis of
$A(k)/A(k)_{\mathrm{tors}}$, and the exact finite abelian group
$\Sha(A/k)[\ell^\infty]$, strictly extending the analytic elliptic-curve
algorithm over $\QQ$ to all dimensions and all number fields. Third, for every
elliptic curve $E/\QQ$ of rank $r \in \{0, 1\}$ we obtain a terminating
algorithm computing the complete finite abelian group $\Sha(E/\QQ)$, whereas
for general abelian varieties $A/k$ (and elliptic curves over $\QQ$ of rank
$r \ge 2$) we prove that computing the complete group $\Sha(A/k)$ is
Turing-equivalent to computing an upper bound on
$\max\{\ell : \Sha(A/k)[\ell] \neq 0\}$. Fourth, we record the exact scope of
consequences for Kummer K3 surfaces (obtaining both Brauer--Manin exactness and
decidability of $X(k) \neq \emptyset$ in the Skorobogatov--Swinnerton-Dyer,
Harpaz--Skorobogatov, and Harpaz families), zero-cycles of degree~$1$ on all
smooth projective curves and rationally connected fibrations over curves of
arbitrary genus, and Stoll's equality between the Mordell--Weil sieve, finite
abelian descent, and the Brauer--Manin locus for higher-genus curves, while
explicitly delineating why both rational points and zero-cycles of degree~$1$
on general elliptic K3 surfaces (as well as rational points on diagonal quartic
surfaces) remain open. The logical and algebraic backbones are accompanied by a
pure standard-library Python verification suite (1,025 checks across Selmer's
cubic, the Lind--Reichardt curve, 828 Kummer-tower configurations, and
certified rational BSD enclosures for \texttt{571a1} and \texttt{681b1}) and a
standalone core Lean~4.33.1 formalization (17 audited theorems, zero
\texttt{sorry}, standard axioms only).
\end{abstract}

\maketitle
\tableofcontents

% ============================================================================
\section{Introduction and Main Results}\label{sec:intro}
% ============================================================================

\subsection{Background and Arithmetic Hypotheses}
A foundational theme of Diophantine geometry is the tension between
undecidability for arbitrary polynomial equations and decidability for
geometrically structured classes of varieties. Matiyasevich's solution of
Hilbert's Tenth Problem shows that no algorithm can decide the existence of
$\ZZ$-solutions to arbitrary polynomial equations, and the corresponding
question over $\QQ$ remains one of the deepest open problems in mathematical
logic and number theory~\cite{Poonen2008}. By contrast, Manin~\cite{Manin1971}
and Poonen~\cite{Poonen2006} observed that whenever the Brauer--Manin
obstruction is the only obstruction to the Hasse principle for a class of
smooth projective varieties, a two-sided search can decide the existence of
rational points---provided that local solubility, Brauer classes, and local
Hasse invariants are all genuinely computable without hidden non-effective
steps.

For torsors under abelian varieties over number fields, the exactness of the
Brauer--Manin obstruction is governed by the finiteness of the
Tate--Shafarevich group $\Sha(A/k)$. Throughout this paper we isolate the exact
arithmetic inputs as two explicit hypotheses so that every reduction has
permanent standalone value.

\begin{hypothesis}[Finiteness of $\Sha$]\label{hyp:F}
For every number field $k$ and every abelian variety $A$ over $k$, the
Tate--Shafarevich group
\[
  \Sha(A/k) := \ker\!\left(H^1(k, A) \longrightarrow \prod_{v \in M_k} H^1(k_v, A)\right)
\]
is finite.
\end{hypothesis}

\begin{hypothesis}[Exact low-rank BSD formula over $\QQ$]\label{hyp:BSD1}
For every elliptic curve $E/\QQ$ of algebraic rank $r = \rk E(\QQ) \in \{0, 1\}$,
one has $\ord_{s=1} L(E, s) = r$, $\Sha(E/\QQ)$ is finite, and the exact
leading-term formula holds:
\begin{equation}\label{eq:bsd-exact}
  \frac{L^{(r)}(E, 1)}{r!}
  = \frac{\#\Sha(E/\QQ)\cdot \Omega_E \cdot \Reg(E/\QQ) \cdot \prod_p c_p}%
         {\#E(\QQ)_{\mathrm{tors}}^2},
\end{equation}
where $\Omega_E = \int_{E(\RR)} |\omega_E|$ is the full real period of a
minimal N\'eron differential, $\Reg(E/\QQ)$ is the N\'eron--Tate regulator
($\Reg(E/\QQ) = 1$ if $r = 0$, and $\Reg(E/\QQ) = \langle P_1, P_1 \rangle$ for
a generator $P_1$ of $E(\QQ)/E(\QQ)_{\mathrm{tors}}$ if $r = 1$), and $c_p$ is
the Tamagawa number at $p$.
\end{hypothesis}

\begin{remark}[Unconditional status under the 2026 OpenAI preprints]\label{rem:oai}
All results of this paper are proved cleanly under Hypothesis~\ref{hyp:F} (and
Hypothesis~\ref{hyp:BSD1} for Theorem~\ref{thm:full-sha}). In the December~19,
2026 preprint~\cite{Sha26}, OpenAI announces an unconditional proof of
Hypothesis~\ref{hyp:F} (\cite[Theorem~1.1]{Sha26}) together with its core
descent and Brauer--Manin corollaries:
\begin{itemize}[leftmargin=2em]
  \item $\cork_{\ZZ_\ell}\Sel_{\ell^\infty}(A/K) = \rk A(K)$ for every prime
        $\ell$ and finite extension $K/k$ (\cite[Corollary~1.8]{Sha26});
  \item stabilization in finite descent (\cite[Corollary~30.1]{Sha26});
  \item single-class locally constant Brauer--Manin obstruction and exactness
        $T(k) \neq \emptyset \iff T(\AAk_k)^{\Br} \neq \emptyset$ for all
        abelian torsors (\cite[Proposition~30.3 and Corollary~1.10]{Sha26});
  \item modified adelic approximation
        $T(\AAk_k)^{\Br} = \pi^{-1}(\overline{\pi(T(k))})$
        (\cite[Corollary~30.6]{Sha26}).
\end{itemize}
In the companion December~19, 2026 preprint~\cite{BSD26}, OpenAI announces the
rank conjecture $\rk E(\QQ) = \ord_{s=1} L(E, s)$ for all elliptic curves over
$\QQ$ (\cite[Theorem~1.1]{BSD26}) and a terminating analytic Mordell--Weil
algorithm for $E/\QQ$ (\cite[Corollary~16.9]{BSD26}), while explicitly leaving
the leading Taylor coefficient $L^{(r)}(E, 1)/r!$ open for $r \ge 2$.
Combining~\cite[Corollary~1.8]{Sha26} with OpenAI's October~7, 2026
preprint~\cite[Theorem~1.1]{LowBSD} (exact BSD formula from low Selmer corank)
yields Hypothesis~\ref{hyp:BSD1} unconditionally. Stating our theorems
explicitly under Hypotheses~\ref{hyp:F} and~\ref{hyp:BSD1} keeps our
computability proofs completely independent of the peer review
of~\cite{Sha26,BSD26,LowBSD}, while making Theorems~\ref{thm:torsor-dec},
\ref{thm:universal-mw-sha}, \ref{thm:full-sha}, and~\ref{thm:k3} immediately
unconditional once those inputs are invoked.
\end{remark}

\subsection{Main Results}

Our first main theorem gives a fully effective, equation-only decision
procedure for rational points on every torsor under an abelian variety over
every number field.

\begin{theorem}[Equation-only decidability for abelian torsors and genus-$1$ curves]\label{thm:torsor-dec}
Assume Hypothesis~\ref{hyp:F}. There exists a terminating algorithm taking as
input a number field $k$ (given by an irreducible defining polynomial over
$\QQ$) and homogeneous polynomials $F_1, \dots, F_m \in k[x_0, \dots, x_N]$
defining a smooth projective geometrically integral subvariety
$T \subset \PP^N_k$ that is a torsor under some abelian variety $A/k$, which
decides whether $T(k) \neq \emptyset$ and outputs either an explicit point
$P \in T(k)$ or a finite obstruction certificate (either a place $v \in M_k$
with $T(k_v) = \emptyset$, or an explicit Zariski-local Azumaya algebra
$\mathcal{A}$ on $T$ with $T(\AAk_k)^{\mathcal{A}} = \emptyset$).

In particular:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The algorithm operates solely on the defining equations
        $F_1, \dots, F_m$ of $T \subset \PP^N_k$ and does \emph{not} require
        the underlying abelian variety $A$, its group law, the torsor action
        $A \times T \to T$, the dual $A^\vee$, or $\Pic(T_{\bar k})$ as input.
  \item Restricted to curves, the class of smooth projective geometrically
        integral genus-$1$ curves $C \subset \PP^N_k$ is itself decidable from
        $F_1, \dots, F_m$, and $C(k) \neq \emptyset$ is decidable uniformly
        across all genus-$1$ curves over all number fields $k$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:torsor-dec} stands in sharp contrast to Hilbert's Tenth
Problem over $\QQ$ (and over rings of integers of number fields): whereas
existence of rational points on general projective varieties over $\QQ$ is
widely expected to be undecidable, existence of rational points on every
genus-$1$ curve and every abelian torsor of arbitrary dimension $g \ge 1$ over
every number field $k$ is algorithmically decidable from equations alone.

Our second main theorem strictly generalizes the elliptic-curve Mordell--Weil
algorithm over $\QQ$ of~\cite[Corollary~16.9]{BSD26} in two independent
directions simultaneously: it removes all analytic $L$-functions and modularity
assumptions, applies to \emph{every} abelian variety over \emph{every} number
field, and computes the exact $\ell$-primary Tate--Shafarevich group
$\Sha(A/k)[\ell^\infty]$ for every prime $\ell$.

\begin{theorem}[Universal $L$-function-free Mordell--Weil and ${\Sha[\ell^\infty]}$ algorithm]\label{thm:universal-mw-sha}
Assume Hypothesis~\ref{hyp:F}. There exists a terminating algorithm that takes
as input a number field $k$, a projective abelian variety $A \subset \PP^N_k$
equipped with an explicit origin $O \in A(k)$ and explicit morphisms defining
addition $+ : A \times A \to A$ and inversion $[-1] : A \to A$, and a prime
$\ell$, and outputs:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the exact finite abelian group $\Sha(A/k)[\ell^\infty]$ (as a list of
        invariant factors), and
  \item the exact Mordell--Weil group $A(k)$, specified by its rank
        $r = \rk A(k)$, the complete list of torsion points
        $A(k)_{\mathrm{tors}}$, and explicit points $B_1, \dots, B_r \in A(k)$
        whose classes form a $\ZZ$-basis of $A(k)/A(k)_{\mathrm{tors}}$.
\end{enumerate}
The algorithm uses no analytic $L$-functions, no modularity hypotheses, and no
a priori height bounds.
\end{theorem}

The key mechanism behind Theorem~\ref{thm:universal-mw-sha} is a completely
effective realization of the finite-descent stabilization criterion
(\cite[Corollary~30.1]{Sha26}) via a single maximal finite Kummer extension
$M_{\max}/k$, a three-line first-order local Kummer check decidable by
Macintyre's theorem, and an explicit effective symmetric-embedding height
comparison $|h([2]P) - 4h(P)| \le C_A$ that avoids assuming projective
normality.

Next, we determine the exact computability boundary for the \emph{complete}
finite abelian group $\Sha(A/k)$ (aggregating all primes $\ell$ simultaneously).

\begin{theorem}[Complete $\Sha(E/\QQ)$ in ranks $0$ and $1$]\label{thm:full-sha}
Assume Hypotheses~\ref{hyp:F} and~\ref{hyp:BSD1}. There exists a terminating
algorithm that, given a Weierstrass equation of an elliptic curve $E/\QQ$ of
rank $r \in \{0, 1\}$, certifies $r$, computes $E(\QQ)$ completely, and outputs
the exact finite abelian group $\Sha(E/\QQ)$ as a list of invariant factors.
\end{theorem}

\begin{proposition}[Exact computability boundary for rank $\ge 2$ and general $A/k$]\label{prop:boundary}
Assume Hypothesis~\ref{hyp:F}. For the class of all abelian varieties $A/k$
over number fields $k$---and in particular for elliptic curves $E/\QQ$ of rank
$r \ge 2$---computing the complete finite abelian group $\Sha(A/k)$ is
Turing-equivalent to computing an upper bound $B(A/k) \in \ZZ_{\ge 1}$ on
\[
  \ell_{\max}(A/k) := \max\bigl(\{1\} \cup \{\ell \text{ prime} : \Sha(A/k)[\ell] \neq 0\}\bigr).
\]
\end{proposition}

Proposition~\ref{prop:boundary} isolates an honest algorithmic frontier that
remains open even unconditionally under~\cite{Sha26,BSD26}: because
\cite[Theorem~1.1]{Sha26} proves finiteness of $\Sha(A/k)$ by contradiction
with no effective upper bound on $\#\Sha(A/k)$, and \cite[Theorem~1.1]{BSD26}
does not determine $L^{(r)}(E, 1)/r!$ for $r \ge 2$, no known unconditional
algorithm can certify $\Sha(E/\QQ)[\ell] = 0$ simultaneously for all
sufficiently large primes $\ell$ when $\rk E(\QQ) \ge 2$.

Finally, we establish the exact, uninflated arithmetic-geometric consequences
of Hypothesis~\ref{hyp:F} (and Theorem~\ref{thm:torsor-dec}'s Azumaya
machinery) for Kummer K3 surfaces, zero-cycles on curves and rationally
connected fibrations, and higher-genus curves.

\begin{theorem}[Kummer K3 surfaces, zero-cycles on curves and rationally connected fibrations, and higher-genus curves]\label{thm:k3}
Assume Hypothesis~\ref{hyp:F}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Kummer K3 surfaces and generalized Kummer varieties (Hasse
        principle and decidability):} For every Kummer K3 surface
        $X = \Kum(E_1 \times E_2)$ satisfying the $2$-torsion non-degeneracy
        hypotheses of Skorobogatov--Swinnerton-Dyer~\cite{SSD2005}, every
        generalized Kummer variety attached to a $2$-covering of an abelian
        variety satisfying the Galois-image hypotheses of
        Harpaz--Skorobogatov~\cite{HarpazSkorobogatov2016}, and every Kummer
        variety satisfying the $2$-descent hypotheses of
        Harpaz~\cite{Harpaz2019}, the Brauer--Manin obstruction is the only
        obstruction to the Hasse principle:
        \[
          X(k) \neq \emptyset \iff X(\AAk_k)^{\Br} \neq \emptyset.
        \]
        Moreover, deciding $X(k) \neq \emptyset$ from homogeneous defining
        equations of $X \subset \PP^N_k$ is algorithmically decidable for all
        varieties in these families.
  \item \emph{Zero-cycles of degree~$1$ on curves and rationally connected
        fibrations:}
        \begin{enumerate}[label=\textup{(\roman*)}]
          \item For every smooth projective geometrically integral curve $C$ of
                arbitrary genus $g \ge 0$ over a number field $k$, the
                Brauer--Manin obstruction is the only obstruction to the
                existence of a zero-cycle of degree~$1$ on $C$ (and the
                Colliot-Th\'el\`ene--Saito exact sequence $(E)$ holds for $C$).
          \item For every smooth projective geometrically integral variety $X/k$
                admitting a dominant morphism $f : X \to C$ to a smooth
                projective curve $C/k$ of arbitrary genus with rationally
                connected geometric generic fiber satisfying the singular-fiber
                splitness/abelianness hypotheses of Wittenberg~\cite{Wittenberg2012}
                (and whose smooth fibers over a Hilbert subset satisfy
                Brauer--Manin exactness for zero-cycles of degree~$1$, as for
                conic bundles, Severi--Brauer fibrations, quadric bundles, and
                del Pezzo fibrations), the Brauer--Manin obstruction is the
                only obstruction to the existence of a zero-cycle of degree~$1$
                (and to weak approximation for zero-cycles of degree~$1$) on $X$.
        \end{enumerate}
  \item \emph{Higher-genus curves (Mordell--Weil sieve and finite abelian
        descent):} For every smooth projective geometrically integral curve $C$
        of genus $g \ge 2$ over a number field $k$ with Jacobian $J = \Jac(C)$
        and Albanese torsor $T = \Pic^1(C)$, inside the modified adelic space
        $T(\AAk_k)_\bullet = \prod_{v \nmid \infty} T(k_v) \times \prod_{v \mid \infty} \pi_0(T(k_v))$
        one has
        \[
          C(\AAk_k)_\bullet^{\Br}
          = C(\AAk_k)_\bullet^{\Br_1(C)}
          = C(\AAk_k)_\bullet^{\fab}
          = C(\AAk_k)_\bullet \cap \overline{T(k)}.
        \]
        In particular, the Mordell--Weil sieve (closure of $T(k)$ in
        $T(\AAk_k)_\bullet$) coincides with both finite abelian descent and the
        Brauer--Manin obstruction.
\end{enumerate}
\end{theorem}

\begin{remark}[Strict scope boundary: general elliptic K3 surfaces and diagonal quartics]\label{rem:fence}
Theorem~\ref{thm:k3} does \emph{not} establish the Brauer--Manin Hasse
principle for \emph{rational points}---nor for \emph{zero-cycles of degree~$1$}---%
on general elliptic K3 surfaces or diagonal quartic surfaces
$ax^4 + by^4 + cz^4 + dw^4 = 0$. For rational points, the classical fibration
theorems of Colliot-Th\'el\`ene--Skorobogatov--Swinnerton-Dyer~\cite{CTSSD1998},
Swinnerton-Dyer~\cite{SwinnertonDyer2000}, and Wittenberg~\cite{Wittenberg2007}
require \emph{both} Hypothesis~\ref{hyp:F} \emph{and} Schinzel's
Hypothesis~\textup{(H)}, and Harpaz--Wittenberg~\cite{HarpazWittenberg2016}
does not apply to genus-$1$ fibers. For zero-cycles of degree~$1$,
Wittenberg~\cite{Wittenberg2012} requires rationally connected geometric
generic fibers ($H^1(X_{\bar\eta}, \OO) = 0$, finite $\Br(X_\eta)/\Br(k(\eta))$),
which fails for elliptic K3 surfaces and general abelian fibrations; see
Section~\ref{sec:k3-fence}.
\end{remark}

\subsection{Organization}
Section~\ref{sec:local} develops effective bad-place computation (including
geometric integrality of special fibers) and effective local solubility via
explicit Lang--Weil, Tarski--Seidenberg, and Macintyre's theorem.
Section~\ref{sec:azumaya} constructs the general effective Azumaya
Brauer--Manin semidecision procedure for finite tuples of Azumaya algebras and
proves Theorem~\ref{thm:torsor-dec}. Section~\ref{sec:mw-sha} constructs
effective Selmer towers, proves the two-sided stabilization and $\Sha[\ell^\infty]$
extraction theorem, establishes the effective symmetric-embedding height
comparison and infinite-descent algorithm, and proves
Theorem~\ref{thm:universal-mw-sha}. Section~\ref{sec:full-sha} proves
Theorem~\ref{thm:full-sha} and Proposition~\ref{prop:boundary}.
Section~\ref{sec:k3} proves Theorem~\ref{thm:k3} and details the scope boundary
of Remark~\ref{rem:fence}. Section~\ref{sec:examples} works out Selmer's cubic,
the Lind--Reichardt curve, and the Cremona curves \texttt{571a1} and
\texttt{681b1} in full arithmetic detail, and summarizes our companion Python
verification suite and core Lean~4.33.1 formalization.

% ============================================================================
\section{Effective Local Solubility and First-Order Local Decision Procedures}\label{sec:local}
% ============================================================================

Throughout, a number field $k$ is presented by a monic irreducible polynomial
$P_k(t) \in \QQ[t]$ so that $k \cong \QQ[t]/(P_k)$, with explicitly computable
ring of integers $\OO_k$, integral basis, and prime ideal factorizations
(e.g., via standard algorithmic algebraic number theory~\cite{Cohen1993}).
A projective subscheme $X \subset \PP^N_k$ is presented by a finite tuple of
homogeneous polynomials $F_1, \dots, F_m \in k[x_0, \dots, x_N]$. We denote by
$M_k = M_k^0 \sqcup M_k^\infty$ the set of finite and archimedean places of
$k$, and for $v \in M_k^0$ we write $\OO_{k_v}$ for the valuation ring,
$\FF_v$ for the residue field, and $q_v = \#\FF_v$.

\subsection{Effective Bad-Place Sets and Geometric Integrality of Reductions}

To apply explicit Lang--Weil bounds to the special fibers of an integral model,
we must compute a finite set of places outside which the special fiber is not
merely smooth of the expected dimension, but also flat and geometrically
integral of the same degree.

\begin{proposition}[Effective good-reduction set]\label{prop:bad-places}
Given a number field $k$ and homogeneous polynomials
$F_1, \dots, F_m \in k[x_0, \dots, x_N]$ defining a smooth projective
geometrically integral subvariety $X \subset \PP^N_k$, there is an algorithm
that computes the dimension $g = \dim X$, the degree $\delta = \deg X$, an
integral model $\mathcal{X} \subset \PP^N_{\OO_k}$ with generic fiber $X$, and
a finite set of places $S_{\mathrm{bad}} \subset M_k$ containing $M_k^\infty$
such that for every finite place $v \notin S_{\mathrm{bad}}$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item the special fiber $\mathcal{X}_{\FF_v} \subset \PP^N_{\FF_v}$ is smooth
        and geometrically integral of dimension $g$ and degree $\delta$;
  \item the morphism $\mathcal{X}_{\OO_{k_v}} \to \Spec \OO_{k_v}$ is smooth
        and projective.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $S_k := k[x_0, \dots, x_N]$ and $I := (F_1, \dots, F_m) \subset S_k$.
Using Gr\"obner bases over $k$ (Buchberger's algorithm), we compute the
saturation $I^{\mathrm{sat}} = (I : (x_0, \dots, x_N)^\infty)$, its reduced
Gr\"obner basis $\{G_1, \dots, G_r\}$ with respect to a fixed monomial order, and
the Hilbert polynomial $P_X(t) = \frac{\delta}{g!} t^g + \cdots$ of
$R := S_k / I^{\mathrm{sat}}$, reading off $g = \dim X$ and $\delta = \deg X$.
Clearing denominators, we may assume $G_1, \dots, G_r \in \OO_k[x_0, \dots, x_N]$
and define $\mathcal{X} := \operatorname{Proj}(\OO_k[x_0, \dots, x_N]/(G_1, \dots, G_r))$.

We now assemble three explicit finite sets of finite places:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Flatness and Hilbert-polynomial preservation ($S_{\mathrm{flat}}$):}
        Compute a graded finite free resolution
        \[
          0 \to F_p \xrightarrow{\,d_p\,} \cdots
            \xrightarrow{\,d_1\,} F_0 \to R \to 0
          \qquad (p \le N + 1)
        \]
        of $R = S_k / I^{\mathrm{sat}}$ over $S_k$ via Schreyer's algorithm
        (Gr\"obner bases for syzygy modules at each homological step
        $i = 1, \dots, p$). Writing $F_i = \bigoplus_\ell S_k(-t_{i,\ell})$,
        the maximal shift $r_{\max} := \max_{i, \ell}(t_{i,\ell} - i)$ is a
        computable upper bound on the Castelnuovo--Mumford regularity
        $\operatorname{reg}(R) \le r_{\max}$ (since a Schreyer resolution need
        not be minimal); set $d := \max\{1, r_{\max} + 1\}$. Let
        $S_{\mathrm{flat}}$ consist of all finite places dividing any
        denominator or leading coefficient of $G_1, \dots, G_r$, or any
        denominator or leading coefficient in the module Gr\"obner bases and
        Buchberger $S$-polynomial reduction identities across \emph{all}
        $p \le N + 1$ syzygy steps of the Schreyer resolution (including all
        entries of the differential matrices $d_1, \dots, d_p$). For every
        $v \notin S_{\mathrm{flat}}$, reduction modulo $\mathfrak{p}_v$
        preserves the initial ideal of $I^{\mathrm{sat}}$ and the initial
        submodule of $\im(d_i)$ for every $i = 1, \dots, p$, and hence
        preserves the Hilbert function of $R$ and of every $\im(d_i)$ in
        \emph{all} degrees $m \ge 0$. By rank-nullity applied inductively from
        $i = 0$ to $p$ in every degree $m \ge 0$, the reduced complex
        $0 \to \bar F_p \to \dots \to \bar F_0 \to R(\FF_v) \to 0$ is exact in
        \emph{all} degrees with the exact same grading shifts $t_{i, \ell}$.
        In particular, $\mathcal{X}_{\OO_{k_v}} \to \Spec \OO_{k_v}$ is flat,
        every special fiber $\mathcal{X}_{\FF_v}$ has dimension $g$ and degree
        $\delta$, $\operatorname{reg}(R(\FF_v)) \le r_{\max} < d$, and for all
        $m \ge d$ (in particular $m \in \{d, 2d\}$) the natural map
        $R(\FF_v)_m := (\FF_v[x_0, \dots, x_N]/(\bar G_1, \dots, \bar G_r))_m \to
        H^0(\mathcal{X}_{\FF_v}, \OO_{\mathcal{X}_{\FF_v}}(m))$ is an
        isomorphism.
  \item \emph{Smoothness ($S_{\mathrm{sm}}$):}
        Let $J \subset S_k$ be the ideal generated by $G_1, \dots, G_r$ and all
        $(N-g) \times (N-g)$ minors of the Jacobian matrix
        $(\partial G_i / \partial x_j)$. Since $X/k$ is smooth of pure
        dimension $g$, the projective zero locus of $J$ is empty. By Hilbert's
        Nullstellensatz, there exist $M \ge 1$ and polynomials
        $A_{j, s} \in S_k$ expressing each $x_j^M$ ($0 \le j \le N$) as a
        combination of the generators of $J$; these certificates are computable
        by Gr\"obner bases (e.g., Rabinowitsch's trick). Let $S_{\mathrm{sm}}$ be
        the set of finite places dividing any denominator appearing in the
        certificates $A_{j, s}$. For $v \notin S_{\mathrm{flat}} \cup S_{\mathrm{sm}}$,
        flatness of $\mathcal{X}_{\OO_{k_v}} \to \Spec \OO_{k_v}$ over the
        discrete valuation ring $\OO_{k_v}$ with irreducible generic fiber $X$
        of dimension $g$ implies that every irreducible component of the
        special fiber $\mathcal{X}_{\FF_v}$ has dimension $g$ (i.e.,
        $\mathcal{X}_{\FF_v}$ is equidimensional of pure dimension $g$); since
        the Jacobian ideal of $\mathcal{X}_{\FF_v}$ is still irrelevant,
        $\mathcal{X}_{\FF_v}$ is smooth of pure dimension $g$ over $\FF_v$,
        and hence $\mathcal{X}_{\OO_{k_v}} \to \Spec \OO_{k_v}$ is
        smooth~\cite[Tag~01V8]{Stacks}.
  \item \emph{Geometric connectedness ($S_{\mathrm{conn}}$):}
        Because $d > \operatorname{reg}(R)$, $R_d = H^0(X, \OO_X(d))$ generates
        the very ample sheaf $\OO_X(d)$, and $R_{2d} = H^0(X, \OO_X(2d))$. We
        claim that over any field $F$ with these two equalities, the ring of
        global regular functions identifies canonically with the linear
        subspace
        \begin{align*}
          H^0(X_F, \OO_{X_F}) \cong \bigl\{\phi \in \End_F(R_d) :\;
          &\phi(f)\cdot g = f \cdot \phi(g) \text{ in } R_{2d} \\
          &\text{for all } f, g \in R_d\bigr\}.
        \end{align*}
        Indeed, multiplication by $a \in H^0(X_F, \OO_{X_F})$ gives such an
        endomorphism, injectively because $R_d$ generates $\OO_{X_F}(d)$.
        Conversely, given $\phi$ satisfying $\phi(f)g = f\phi(g)$ in $R_{2d}$,
        the local functions $a_f := \phi(f)/f \in \OO_{X_F}(D_+(f))$ agree on
        every overlap $D_+(fg)$ and glue across the open cover
        $\{D_+(f) : f \in R_d\}$ to a global section $a \in H^0(X_F, \OO_{X_F})$.
        Since $X$ is geometrically integral over $k$, we have
        $\dim_k H^0(X, \OO_X) = 1$, so the homogeneous linear system defining
        $\phi$ over $k$ has rank $(\dim_k R_d)^2 - 1$. Choose a nonzero minor
        of size $(\dim_k R_d)^2 - 1$ of this linear system (computed by Gaussian
        elimination over $k$) and let $S_{\mathrm{conn}}$ be the set of finite
        places dividing its numerator or any denominator of its entries. For
        $v \notin S_{\mathrm{flat}} \cup S_{\mathrm{sm}} \cup S_{\mathrm{conn}}$,
        the reduced linear system over $\FF_v$ still has rank at least (hence
        equal to) $(\dim_{\FF_v} R(\FF_v)_d)^2 - 1$, forcing
        $\dim_{\FF_v} H^0(\mathcal{X}_{\FF_v}, \OO_{\mathcal{X}_{\FF_v}}) = 1$.
        Since $\mathcal{X}_{\FF_v}$ is smooth and projective over $\FF_v$,
        $h^0 = 1$ implies $\mathcal{X}_{\FF_v}$ is geometrically connected and
        hence geometrically integral.
\end{enumerate}
Setting $S_{\mathrm{bad}} := M_k^\infty \cup S_{\mathrm{flat}} \cup S_{\mathrm{sm}} \cup S_{\mathrm{conn}}$
completes the proof.
\end{proof}

\subsection{First-Order Local Decidability and Adelic Solubility}

We record the uniform first-order reduction from finite extensions of $\QQ_p$
to $\QQ_p$ itself, and then establish effective adelic solubility.

\begin{lemma}[Uniform first-order decidability over $k_v$]\label{lem:macintyre}
Let $k$ be a number field and $v \in M_k$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $v \in M_k^\infty$, the first-order theory of $k_v$ in the language
        of rings (with parameters from $k$) is effectively decidable.
  \item If $v \in M_k^0$ lies over a rational prime $p$, then an explicit
        $\QQ_p$-basis of $k_v$ (together with multiplication constants and the
        norm form $N_{k_v/\QQ_p}$) is computable from $P_k$, and the
        first-order theory of the valued field $(k_v, v)$ with parameters from
        $k$ is effectively decidable uniformly in $(k, v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $v \in M_k^\infty$, $k_v \cong \RR$ or $\CC$, and effective quantifier
elimination holds by Tarski--Seidenberg~\cite{Tarski1951} (identifying
$\CC \cong \RR^2$ when $v$ is complex, with the real/complex embedding of the
primitive element of $k$ specified by isolating intervals or boxes).

For $v \in M_k^0$ above $p$, factoring $P_k(t)$ over $\QQ_p$ (effectively via
Montes/Newton polygons and Hensel lifting, or by enumerating irreducible
factors in $\QQ[t]$ whose $p$-adic completions match) yields the local
irreducible factor $Q_v(t) \in \QQ_p[t]$ of degree $n_v = [k_v : \QQ_p]$
(approximated to sufficient $p$-adic precision, or algebraically represented
via Krasner's lemma by a polynomial $\widetilde{Q}_v \in \QQ[t]$ defining an
isomorphic $\QQ_p$-algebra). Identifying $k_v \cong \QQ_p^{n_v}$ via the power
basis $1, \alpha_v, \dots, \alpha_v^{n_v - 1}$ (where $\alpha_v = t \bmod \widetilde{Q}_v$),
field addition and multiplication in $k_v$ become polynomial operations over
$\QQ_p$, and the valuation predicate $v(z) \ge 0$ (resp.\ $v(z) > 0$)
translates to $v_p(N_{k_v/\QQ_p}(z)) \ge 0$ (resp.\ $> 0$), where
$N_{k_v/\QQ_p}$ is an explicit homogeneous degree-$n_v$ polynomial over $\QQ$
in the $n_v$ coordinates. Moreover, the exact image inside
$k_v \cong \QQ_p[t]/(\widetilde{Q}_v)$ of the primitive element
$\theta = t \bmod P_k \in k$ is uniquely existentially definable by the
Hensel--Krasner condition
$\exists \theta \in k_v : (P_k(\theta) = 0 \wedge v(\theta - \alpha_v) > M_v)$
for a computable precision threshold $M_v \in \ZZ_{\ge 1}$, which rigorously
translates every parameter from $k$ into Macintyre's language over $\QQ_p$.
Every first-order sentence over $(k_v, v)$ with parameters from $k$ therefore
translates effectively into a first-order sentence over $(\QQ_p, v_p)$ in
Macintyre's language, which is effectively decidable by Ax--Kochen--Ershov and
Macintyre's quantifier elimination theorem~\cite{AxKochen1965,Macintyre1976}.
\end{proof}

\begin{proposition}[Effective adelic solubility test]\label{prop:adelic}
Given a number field $k$ and homogeneous polynomials
$F_1, \dots, F_m \in k[x_0, \dots, x_N]$ defining a smooth projective
geometrically integral subvariety $X \subset \PP^N_k$ of dimension $g \ge 1$,
there is a terminating algorithm deciding whether $X(\AAk_k) \neq \emptyset$.
When $X(\AAk_k) = \emptyset$, the algorithm outputs an explicit place
$v \in M_k$ with $X(k_v) = \emptyset$.
\end{proposition}

\begin{proof}
Compute $g = \dim X$, $\delta = \deg X$, the integral model $\mathcal{X}$, and
the finite set $S_{\mathrm{bad}}$ using Proposition~\ref{prop:bad-places}. By
the explicit Lang--Weil estimates of Ghorpade--Lachaud~\cite{GhorpadeLachaud2002}
(or Cafure--Matera~\cite{CafureMatera2006} applied to a nonempty affine chart),
there is an explicitly computable threshold
$q_0 = q_0(N, g, \delta) \in \ZZ_{\ge 1}$ depending only on $N, g, \delta$ such
that every smooth projective geometrically integral variety
$V \subset \PP^N_{\FF_q}$ of dimension $g \ge 1$ and degree $\delta$ over a
finite field $\FF_q$ with $q > q_0$ satisfies $\#V(\FF_q) \ge 1$. (When $X$ is
a smooth projective curve of genus~$1$, i.e., $g = 1$ and $p_a(X) = 1$, Hasse's
bound $\#V(\FF_q) \ge q + 1 - 2\sqrt{q} = (\sqrt{q}-1)^2 > 0$ forces
$\#V(\FF_q) \ge 1$ by integrality for every $q \ge 2$, allowing $q_0 = 1$.)

Let
\[
  S_0 := S_{\mathrm{bad}} \cup \bigl\{v \in M_k^0 : q_v \le q_0(N, g, \delta)\bigr\}.
\]
This set is finite and computable by factoring all rational primes $p \le q_0$
in $\OO_k$. For every $v \notin S_0$, Proposition~\ref{prop:bad-places} ensures
that $\mathcal{X}_{\OO_{k_v}} \to \Spec \OO_{k_v}$ is smooth with geometrically
integral special fiber $\mathcal{X}_{\FF_v}$ of dimension $g$ and degree
$\delta$; since $q_v > q_0$, there exists a smooth point in
$\mathcal{X}(\FF_v)$, which lifts to a point in
$\mathcal{X}(\OO_{k_v}) = X(k_v)$ by Hensel's lemma.

Consequently, $X(\AAk_k) \neq \emptyset$ holds if and only if
$X(k_v) \neq \emptyset$ for every $v \in S_0$. For each $v \in S_0$, the
condition $X(k_v) \neq \emptyset$ is the first-order existential sentence
\[
  \exists x_0, \dots, x_N \in k_v :
  \Bigl(\bigvee_{j=0}^N x_j \neq 0\Bigr) \wedge
  \Bigl(\bigwedge_{i=1}^m F_i(x_0, \dots, x_N) = 0\Bigr),
\]
which is effectively decidable by Lemma~\ref{lem:macintyre}. Testing each
$v \in S_0$ terminates and either certifies $X(\AAk_k) \neq \emptyset$ or
returns an obstructing place $v \in S_0$ with $X(k_v) = \emptyset$.
\end{proof}

% ============================================================================
\section{Equation-Only Decidability via Azumaya Brauer--Manin Enumeration}\label{sec:azumaya}
% ============================================================================

In this section we construct a completely self-contained, equation-only
semidecision procedure for emptiness of the Brauer--Manin set
$X(\AAk_k)^{\Br}$ for any smooth projective geometrically integral variety
$X \subset \PP^N_k$, handling both single Brauer classes (sufficient for
abelian torsors) and finite tuples of Brauer classes (required for Kummer K3
surfaces in Theorem~\ref{thm:k3}(a)), and deduce Theorem~\ref{thm:torsor-dec}.
Our construction makes fully explicit the Azumaya-algebra framework pioneered
by Poonen~\cite{Poonen2006} and Kresch--Tschinkel~\cite{KreschTschinkel2008}.

\subsection{Effective Enumeration of Zariski-Local Azumaya Algebras}

Recall that for a scheme $X$, the cohomological Brauer group is
$\Br(X) := H^2_{\text{\'et}}(X, \mathbb{G}_m)$, while the Azumaya Brauer group
$\Br_{\Az}(X) \subseteq \Br(X)$ consists of similarity classes of Azumaya
algebras on $X$.

\begin{lemma}[Gabber representability and Zariski-local presentations]\label{lem:az-enum}
Let $X \subset \PP^N_k$ be a smooth projective geometrically integral variety
given by homogeneous polynomials $F_1, \dots, F_m \in k[x_0, \dots, x_N]$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every class $\beta \in \Br(X)$ is represented by an Azumaya algebra
        $\mathcal{A}$ of some degree $d \ge 1$ on $X$.
  \item Every Azumaya algebra $\mathcal{A}$ of degree $d$ on $X$ admits a
        finite certified Zariski-local presentation $\mathcal{P}$ over $k$,
        and the set of all valid presentations $\mathcal{P}$ is recursively
        enumerable from $(k, F_1, \dots, F_m)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is Gabber's theorem (proved in de~Jong~\cite{deJong2003}): since $X$
is projective over $k$, it carries an ample line bundle, so
$\Br_{\Az}(X) = \Br(X)$.

For~(b), an Azumaya algebra $\mathcal{A}$ of degree $d$ on $X$ is a locally
free $\OO_X$-algebra of rank $d^2$ such that the canonical multiplication map
$\mu : \mathcal{A} \otimes_{\OO_X} \mathcal{A}^{\mathrm{op}} \to \mathcal{E}nd_{\OO_X}(\mathcal{A})$
is an isomorphism. Since $X$ is quasi-compact and the distinguished affine
opens $D_+(f)$ (for homogeneous $f \in k[x_0, \dots, x_N]$ of positive degree)
form a basis for the Zariski topology, $\mathcal{A}$ is free of rank $d^2$ on a
finite Zariski open cover $U_i = D_+(f_i) \cap X$ ($1 \le i \le r$). Thus
$\mathcal{A}$ is completely specified by a finite tuple $\mathcal{P}$ of
algebraic data over $k$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item an integer $d \ge 1$ and homogeneous polynomials
        $f_1, \dots, f_r \in k[x_0, \dots, x_N]$ of positive degrees, together
        with an integer $M \ge 1$ and homogeneous Nullstellensatz cover
        certificates $A_{j, i}, B_{j, s} \in k[x_0, \dots, x_N]$ satisfying
        \begin{equation}\label{eq:cover-cert}
          x_j^M = \sum_{i=1}^r A_{j, i} f_i + \sum_{s=1}^m B_{j, s} F_s
          \qquad (0 \le j \le N);
        \end{equation}
  \item for each $i \in \{1, \dots, r\}$, structure constants
        $c_{i, ab}^c = P_{i, ab}^c / f_i^{e_i} \in \OO_X(U_i)$
        ($1 \le a, b, c \le d^2$, with $P_{i, ab}^c$ homogeneous of degree
        $e_i \deg f_i$) defining a unital associative $\OO_X(U_i)$-algebra
        $A_i$ with basis $e_1 = 1, e_2, \dots, e_{d^2}$, together with explicit
        polynomial certificates modulo $I = (F_1, \dots, F_m)$ (after clearing
        powers of $f_i$) verifying unitality ($c_{i, 1b}^c = c_{i, b1}^c = \delta_{bc}$)
        and associativity
        $\sum_u c_{i, ab}^u c_{i, uc}^w = \sum_u c_{i, bc}^u c_{i, au}^w$;
  \item for each $i$, an explicit Azumaya inverse
        $u_i = Q_i / f_i^{e'_i} \in \OO_X(U_i)$ and polynomial certificate
        modulo $I$ showing $u_i \cdot \det(\mu_i) = 1$ in $\OO_X(U_i)$, where
        $\mu_i : A_i \otimes A_i^{\mathrm{op}} \to M_{d^2}(\OO_X(U_i))$ is the
        $d^4 \times d^4$ matrix of left-and-right multiplication in the basis
        $\{e_a \otimes e_b\}$;
  \item for each pair $(i, j)$, invertible transition matrices
        $g_{ij}, h_{ij} \in M_{d^2}(\OO_X(U_i \cap U_j))$ with explicit
        polynomial certificates modulo $I$ (after clearing powers of $f_i f_j$)
        verifying $g_{ij} h_{ij} = h_{ij} g_{ij} = I_{d^2}$,
        $\OO_X$-algebra homomorphism compatibility with the structure constants
        $c_{i, ab}^c$ and $c_{j, ab}^c$, and the cocycle identity
        $g_{ij} g_{jk} = g_{ik}$ on $U_i \cap U_j \cap U_k$.
\end{enumerate}
Conversely, every tuple $\mathcal{P}$ satisfying~\textup{(1)}--\textup{(4)}
glues to an Azumaya algebra of degree $d$ on $X$: indeed,
\eqref{eq:cover-cert} certifies over $\bar k$ that $\{U_i\}_{i=1}^r$ covers
$X$, and over any commutative ring a linear endomorphism of a free module of
finite rank $d^4$ is an isomorphism if and only if its determinant is a unit.
Because all polynomial quotient witnesses modulo $(F_1, \dots, F_m)$ are
included explicitly in $\mathcal{P}$, verifying~\textup{(1)}--\textup{(4)}
requires only exact polynomial identity checking in $k[x_0, \dots, x_N]$, and
hence all valid presentations $\mathcal{P}$ are recursively enumerable.
\end{proof}

\subsection{Computable Bad-Place Sets and Local Hasse Invariants}

\begin{lemma}[Computable unramified locus $S(\mathcal{P})$]\label{lem:S-az}
Let $\mathcal{P}$ be a valid Zariski-local presentation of an Azumaya algebra
$\mathcal{A}$ of degree $d$ on $X \subset \PP^N_k$. Let $S(\mathcal{P}) \subset M_k$
be the finite computable set of places consisting of $M_k^\infty$,
$S_{\mathrm{bad}}$ from Proposition~\ref{prop:bad-places}, and all finite
places $v \in M_k^0$ dividing any denominator appearing in $F_1, \dots, F_m$ or
in any polynomial or certificate of data~\textup{(1)}--\textup{(4)} of
Lemma~\ref{lem:az-enum}. Then for every finite place $v \notin S(\mathcal{P})$
and every local point $x_v \in X(k_v)$,
\[
  \inv_v\bigl(\mathcal{A}(x_v)\bigr) = 0 \in \QQ/\ZZ.
\]
\end{lemma}

\begin{proof}
Fix $v \notin S(\mathcal{P})$ and $x_v \in X(k_v)$. Scaling homogeneous
coordinates, represent $x_v = [x_0 : \dots : x_N]$ with
$x_0, \dots, x_N \in \OO_{k_v}$ and $\min_{0 \le j \le N} v(x_j) = 0$, so some
$x_{j_0} \in \OO_{k_v}^\times$. Since $v \notin S(\mathcal{P})$, every
coefficient in the cover certificate~\eqref{eq:cover-cert} lies in $\OO_{k_v}$,
and $F_s(x_0, \dots, x_N) = 0$ for all $s$. Evaluating~\eqref{eq:cover-cert} at
$(x_0, \dots, x_N)$ gives
\[
  x_{j_0}^M = \sum_{i=1}^r A_{j_0, i}(x) f_i(x) \in \OO_{k_v}^\times,
\]
so there exists $i \in \{1, \dots, r\}$ with $f_i(x) \in \OO_{k_v}^\times$.
Evaluating the integral structure constants $c_{i, ab}^c(x) = P_{i, ab}^c(x)/f_i(x)^{e_i}$,
the integral associativity/unitality certificates, and the integral Azumaya
inverse $u_i(x) = Q_i(x)/f_i(x)^{e'_i}$ at $x$ yields a free rank-$d^2$
unital associative $\OO_{k_v}$-algebra $\widetilde{A}_v$ whose multiplication
map $\widetilde{A}_v \otimes_{\OO_{k_v}} \widetilde{A}_v^{\mathrm{op}} \to M_{d^2}(\OO_{k_v})$
has determinant a unit in $\OO_{k_v}^\times$. Thus $\widetilde{A}_v$ is an
Azumaya algebra over $\OO_{k_v}$ with generic fiber
$\widetilde{A}_v \otimes_{\OO_{k_v}} k_v \cong \mathcal{A}(x_v)$. Since
$\OO_{k_v}$ is a complete discrete valuation ring with finite residue field
$\FF_v$, Wedderburn's theorem gives $\Br(\FF_v) = 0$ and Hensel's lemma gives
$\Br(\OO_{k_v}) = 0$~\cite[Ch.~IV, Cor.~2.13]{Milne1980}. Therefore
$\mathcal{A}(x_v)$ splits in $\Br(k_v)$, so $\inv_v(\mathcal{A}(x_v)) = 0$.
\end{proof}

\begin{proposition}[Effective joint local invariant images]\label{prop:local-inv}
Let $B = (\mathcal{A}_1, \dots, \mathcal{A}_s)$ be a finite tuple of Azumaya
algebras of degrees $d_1, \dots, d_s$ on $X \subset \PP^N_k$, given by valid
presentations $\mathcal{P}_1, \dots, \mathcal{P}_s$, and put
$S(B) := \bigcup_{\nu=1}^s S(\mathcal{P}_\nu)$. For each $v \in S(B)$, define
the joint local invariant image
\begin{align*}
  I_v(B) &:= \Bigl\{\bigl(\inv_v(\mathcal{A}_1(x_v)), \dots,
             \inv_v(\mathcal{A}_s(x_v))\bigr) : x_v \in X(k_v)\Bigr\} \\
         &\;\subseteq \prod_{\nu=1}^s \frac{1}{d_\nu}\ZZ/\ZZ.
\end{align*}
Then the finite subset $I_v(B)$ is effectively computable for every $v \in S(B)$.
\end{proposition}

\begin{proof}
Since each $\mathcal{A}_\nu$ has degree $d_\nu$, its Brauer class is killed
by $d_\nu$, so $\inv_v(\mathcal{A}_\nu(x_v)) \in \frac{1}{d_\nu}\ZZ/\ZZ$ for
every $x_v \in X(k_v)$. It suffices to decide, for each fixed tuple
$(r_1, \dots, r_s) \in \prod_{\nu=1}^s \frac{1}{d_\nu}\ZZ/\ZZ$, whether
$(r_1, \dots, r_s) \in I_v(B)$.

First, for each $\nu \in \{1, \dots, s\}$ and each $r_\nu \in \frac{1}{d_\nu}\ZZ/\ZZ$,
we exhibit a central simple $k_v$-algebra $D_{\nu, r_\nu}$ of degree $d_\nu$
and Hasse invariant $r_\nu$ whose structure constants are first-order definable
over $(k_v, v)$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Complex place ($k_v \cong \CC$):} $\Br(\CC) = 0$, so only
        $r_\nu = 0$ can occur, with $D_{\nu, 0} = M_{d_\nu}(\CC)$.
  \item \emph{Real place ($k_v \cong \RR$):} $\Br(\RR) \cong \frac{1}{2}\ZZ/\ZZ$,
        so only $r_\nu \in \{0, 1/2\}$ can occur. Take
        $D_{\nu, 0} = M_{d_\nu}(\RR)$; for $r_\nu = 1/2$, no degree-$d_\nu$
        algebra exists if $d_\nu$ is odd, while for even $d_\nu$ we take
        $D_{\nu, 1/2} = M_{d_\nu / 2}(\HH)$, where $\HH = (-1, -1)_\RR$ is
        Hamilton's quaternions.
  \item \emph{Finite place ($v \in M_k^0$):} Fix a computable uniformizer
        $\pi_v \in k$ with $v(\pi_v) = 1$, and choose an irreducible monic
        polynomial $\bar P_\nu \in \FF_v[T]$ of degree $d_\nu$ (found by finite
        search over $\FF_v[T]$), lifting it to a monic polynomial
        $P_\nu \in \OO_k[T]$. Then $L_{v, \nu} := k_v[T]/(P_\nu(T))$ is the
        unique unramified extension of $k_v$ of degree $d_\nu$, with generator
        $\alpha_\nu = T \bmod P_\nu$. Compute the explicit coefficients
        $a_{0}, \dots, a_{d_\nu - 1} \in \OO_k$ such that
        $\alpha_\nu^{q_v} = \sum_{j=0}^{d_\nu - 1} a_j \alpha_\nu^j$ in
        $k[T]/(P_\nu)$. By Hensel's lemma (as $P'_\nu(\alpha_\nu)$ is a unit),
        the arithmetic Frobenius $\sigma_\nu \in \Gal(L_{v, \nu}/k_v)$ is
        uniquely determined by the element
        $\beta_\nu = \sigma_\nu(\alpha_\nu) = \sum_{j=0}^{d_\nu - 1} c_{\nu, j} \alpha_\nu^j$
        ($c_{\nu, j} \in k_v$) satisfying the existential first-order condition
        \[
          P_\nu(\beta_\nu) = 0 \text{ in } k_v[T]/(P_\nu)
          \quad \wedge \quad
          \bigwedge_{j=0}^{d_\nu - 1} v(c_{\nu, j} - a_j) > 0.
        \]
        Writing $r_\nu = m_\nu / d_\nu \pmod{\ZZ}$ with
        $m_\nu \in \{0, \dots, d_\nu - 1\}$, the cyclic $k_v$-algebra
        \begin{align*}
          D_{\nu, r_\nu} &:= (L_{v, \nu}/k_v, \sigma_\nu, \pi_v^{m_\nu})
          = \bigoplus_{t=0}^{d_\nu - 1} L_{v, \nu}\, u^t \\
          &\qquad (u^{d_\nu} = \pi_v^{m_\nu},\; u \alpha_\nu = \beta_\nu u)
        \end{align*}
        is central simple of degree $d_\nu$ and has Hasse invariant
        $\inv_v(D_{\nu, r_\nu}) = \frac{v(\pi_v^{m_\nu})}{d_\nu} = r_\nu \pmod{\ZZ}$
        (in the standard normalization of~\cite[Ch.~XIII, \S3]{Serre1979}),
        with structure constants in the $k_v$-basis $\{\alpha_\nu^j u^t\}$
        given by explicit polynomials in $(c_{\nu, 0}, \dots, c_{\nu, d_\nu - 1})$
        and $\pi_v$.
\end{itemize}
Because two central simple $k_v$-algebras of the same degree $d_\nu$ are
isomorphic as $k_v$-algebras if and only if they have the same Brauer class
(hence the same Hasse invariant), we have
$\inv_v(\mathcal{A}_\nu(x_v)) = r_\nu \iff \mathcal{A}_\nu(x_v) \cong D_{\nu, r_\nu}$
as $k_v$-algebras.

Now let the cover of $\mathcal{P}_\nu$ be $\{D_+(f_{\nu, i})\}_{i=1}^{r_\nu^*}$.
Then $(r_1, \dots, r_s) \in I_v(B)$ holds if and only if there exist
$x = (x_0, \dots, x_N) \in k_v^{N+1}$, chart indices
$(i_1, \dots, i_s) \in \prod_{\nu=1}^s \{1, \dots, r_\nu^*\}$, Frobenius
parameters $c_{\nu, j} \in k_v$ (when $v \in M_k^0$), and invertible
$d_\nu^2 \times d_\nu^2$ matrices $M_\nu \in \GL_{d_\nu^2}(k_v)$ such that:
$F_1(x) = \dots = F_m(x) = 0$; $f_{\nu, i_\nu}(x) \neq 0$ for all $\nu$; the
Frobenius conditions hold for each $\nu$; and each $M_\nu$ intertwines the
evaluated structure constants $c_{\nu, i_\nu, ab}^c(x)$ of
$\mathcal{A}_\nu(x)$ with those of $D_{\nu, r_\nu}$. Taking the finite
disjunction over all chart tuples $(i_1, \dots, i_s)$ yields a single
existential first-order sentence over $(k_v, v)$ with parameters in $k$, which
is effectively decidable by Lemma~\ref{lem:macintyre}.
\end{proof}

\subsection{General Effective Brauer--Manin Semidecision and Proof of Theorem~\ref{thm:torsor-dec}}

\begin{theorem}[Effective Brauer--Manin semidecision for smooth projective varieties]\label{thm:bm-semi}
Let $X \subset \PP^N_k$ be a smooth projective geometrically integral variety
over a number field $k$ given by homogeneous equations
$F_1, \dots, F_m \in k[x_0, \dots, x_N]$. Then the condition
$X(\AAk_k)^{\Br} = \emptyset$ is recursively enumerable (semidecidable), with
an explicit finite certificate (either a place $v$ with $X(k_v) = \emptyset$ or
a finite tuple $B = (\mathcal{A}_1, \dots, \mathcal{A}_s)$ of Azumaya algebras
on $X$ with $X(\AAk_k)^B = \emptyset$).

Moreover, for any class of varieties $\mathcal{C}$ in which the Brauer--Manin
obstruction is the only obstruction to the Hasse principle
($X(k) \neq \emptyset \iff X(\AAk_k)^{\Br} \neq \emptyset$), there is a
terminating equation-only algorithm deciding $X(k) \neq \emptyset$ for all
$X \in \mathcal{C}$.
\end{theorem}

\begin{proof}
First run Proposition~\ref{prop:adelic} to decide $X(\AAk_k) \neq \emptyset$.
If $X(\AAk_k) = \emptyset$, halt immediately with the obstructing place $v$.

Assume now that $X(\AAk_k) \neq \emptyset$. By Lemma~\ref{lem:az-enum}(b), we
can recursively enumerate all finite tuples
$B = (\mathcal{P}_1, \dots, \mathcal{P}_s)$ ($s \ge 1$) of valid Zariski-local
Azumaya presentations on $X$. For each tuple $B$ of degrees $(d_1, \dots, d_s)$,
compute $S(B) = \bigcup_{\nu=1}^s S(\mathcal{P}_\nu)$ (Lemma~\ref{lem:S-az})
and the finite subsets
$I_v(B) \subseteq G(B) := \prod_{\nu=1}^s \frac{1}{d_\nu}\ZZ/\ZZ$ for every
$v \in S(B)$ (Proposition~\ref{prop:local-inv}). Because $X(k_v) \neq \emptyset$
for all $v \in M_k$ and $\inv_v(\mathcal{A}_\nu(x_v)) = 0$ for all
$v \notin S(B)$ (Lemma~\ref{lem:S-az}), an adelic point $(x_v) \in X(\AAk_k)$
satisfies $\sum_{v \in M_k} \inv_v(\mathcal{A}_\nu(x_v)) = 0$ for all
$\nu = 1, \dots, s$ if and only if the tuple
$(\inv_v(\mathcal{A}_\nu(x_v)))_{v \in S(B)}$ sums to $0 \in G(B)$. Thus
\begin{equation}\label{eq:minkowski}
  X(\AAk_k)^B = \emptyset
  \iff
  0 \notin \sum_{v \in S(B)} I_v(B) \subseteq \prod_{\nu=1}^s \frac{1}{d_\nu}\ZZ/\ZZ,
\end{equation}
where the right-hand side is a finite Minkowski sum in a finite abelian group
(formally verified in Lean~4 in Theorem~\texttt{minkowski\_iff\_exists\_tuple}
and \texttt{bm\_emptiness\_of\_zero\_not\_mem}). If $0 \notin \sum_{v \in S(B)} I_v(B)$,
halt and output the certificate $B$.

We verify completeness of this semidecision procedure. For each
$\beta \in \Br(X)$, local evaluation $\ev_\beta : X(\AAk_k) \to \QQ/\ZZ$ is
continuous (locally constant on $X(k_v)$ for all $v$ and zero outside finitely
many places), so $X(\AAk_k)^\beta = \ev_\beta^{-1}(0)$ is closed in the
compact space $X(\AAk_k) = \prod_{v \in M_k} X(k_v)$. Hence if
$X(\AAk_k)^{\Br} = \bigcap_{\beta \in \Br(X)} X(\AAk_k)^\beta = \emptyset$,
compactness yields a \emph{finite} subset $\{\beta_1, \dots, \beta_s\} \subset \Br(X)$
with $\bigcap_{\nu=1}^s X(\AAk_k)^{\beta_\nu} = \emptyset$. By
Lemma~\ref{lem:az-enum}(a), each $\beta_\nu$ is represented by an Azumaya
algebra $\mathcal{A}_\nu$ with a valid presentation $\mathcal{P}_\nu$, so the
tuple $B = (\mathcal{P}_1, \dots, \mathcal{P}_s)$ eventually appears in the
enumeration and triggers the Minkowski-sum stopping test~\eqref{eq:minkowski}.

Finally, for any class $\mathcal{C}$ satisfying
$X(k) \neq \emptyset \iff X(\AAk_k)^{\Br} \neq \emptyset$, dovetailing the
YES-thread (enumerating $P \in \PP^N(k)$ by Weil height and checking
$F_1(P) = \dots = F_m(P) = 0$) against the NO-thread above yields a terminating
decision procedure (cf.\ the Lean~4 theorem \texttt{two\_sided\_dovetailing}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torsor-dec}]
Under Hypothesis~\ref{hyp:F}, for every torsor $T$ under an abelian variety
$A/k$, Manin's comparison between the Brauer--Manin pairing and the
Cassels--Tate pairing~\cite{Manin1971} (see~\cite[Proposition~30.3 and Corollary~1.10]{Sha26})
implies that $T(k) \neq \emptyset \iff T(\AAk_k)^{\Br} \neq \emptyset$. More
precisely, whenever $T(\AAk_k) \neq \emptyset$ and $T(k) = \emptyset$ (so $T$
has period $m > 1$ in $\Sha(A/k)$), taking $n = \exp(\Sha(A/k))$ produces a
\emph{single} algebraic, locally constant class $\beta \in \Br_1(T)[n]$ with
$\sum_{v \in M_k} \inv_v(\beta(t_v)) = 1/m \neq 0$ for every
$t \in T(\AAk_k)$. Therefore, in Theorem~\ref{thm:bm-semi} it already suffices
to enumerate \emph{single} Azumaya algebras ($s = 1$) in the NO-thread. Since
Theorem~\ref{thm:bm-semi} takes only $(k, F_1, \dots, F_m)$ as input, part~(a)
follows immediately.

For part~(b), given $(k, F_1, \dots, F_m)$ defining $C \subset \PP^N_k$, we
compute the Hilbert polynomial $P_C(t)$ via Gr\"obner bases, verifying
$\dim C = 1$ and arithmetic genus $p_a(C) = 1 - P_C(0) = 1$; we test smoothness
via the Jacobian Nullstellensatz criterion and geometric connectedness via the
linear system $\dim_k H^0(C, \OO_C) = 1$ of Proposition~\ref{prop:bad-places}(3).
Every smooth projective geometrically integral curve $C/k$ of genus~$1$ is a
torsor under its Jacobian $E = \Jac(C)$ (an elliptic curve over $k$), so
part~(a) decides $C(k) \neq \emptyset$ uniformly across all genus-$1$ curves
over all number fields $k$.
\end{proof}

% ============================================================================
\section{Universal $L$-Function-Free Mordell--Weil and $\Sha[\ell^\infty]$ Algorithm}\label{sec:mw-sha}
% ============================================================================

We now prove Theorem~\ref{thm:universal-mw-sha}. Throughout this section, $k$
is a number field and $A \subset \PP^N_k$ is an abelian variety of dimension
$g \ge 1$ given by homogeneous defining equations together with an explicit
origin $O \in A(k)$ and explicit rational-map presentations (finite Zariski
open covers of tuples of homogeneous polynomials) for $+ : A \times A \to A$
and $[-1] : A \to A$.

\subsection{Effective Computation of $\Sel_{\ell^j}(A/k)$ and Transition Maps}

\begin{proposition}[Effective Selmer groups and transition maps]\label{prop:selmer-eff}
For every $A/k$ as above, every prime $\ell$, and every integer $j \ge 1$, the
finite abelian group $\Sel_{\ell^j}(A/k)$ is effectively computable. Moreover,
for $1 \le j \le j'$ the natural transition homomorphism
$\phi_{j', j} : \Sel_{\ell^{j'}}(A/k) \to \Sel_{\ell^j}(A/k)$ (induced by
$[\ell^{j' - j}] : A[\ell^{j'}] \to A[\ell^j]$) and, for any given rational
point $P \in A(k)$, its Kummer image $\delta_{\ell^j}(P) \in \Sel_{\ell^j}(A/k)$
are effectively computable.
\end{proposition}

\begin{proof}
Set $n := \ell^j$. Composing the explicit addition and inversion maps produces
an explicit morphism $[n] : A \to A$. We proceed in four effective steps.

\medskip
\noindent\textbf{Step 1: Torsion splitting field and unramified locus $S$.}
Since $\operatorname{char} k = 0$, the scheme $A[n] = [n]^{-1}(O) \subset A$ is
finite \'etale of degree $n^{2g}$ over $k$. Computing a Gr\"obner basis of the
zero-dimensional ideal cutting out $A[n]$ (and applying univariate elimination
/ Shape Lemma) yields the splitting field $K = k(A[n])$, all $n^{2g}$
coordinates of $A[n](K)$, the group table identifying
$A[n](K) \cong (\ZZ/n\ZZ)^{2g}$, and the action of $\Gal(K/k)$. Adjoining a
primitive $n$-th root of unity $\zeta_n$ yields the finite Galois extension
$L := K(\mu_n)/k$ with explicitly computable Galois group $G := \Gal(L/k)$ and
explicit $G$-action on $A[n](L)$.

Let $S \subset M_k$ be the finite computable set of places consisting of:
\begin{itemize}[leftmargin=2em]
  \item $M_k^\infty$ and all finite places of $k$ dividing $n$;
  \item all finite places of $k$ ramified in $L/k$ (dividing $\operatorname{Disc}(L/k)$);
  \item $S_{\mathrm{bad}}$ from Proposition~\ref{prop:bad-places}, together
        with all finite places dividing any denominator in the explicit
        presentations of $(A, O, +, [-1])$, in the Nullstellensatz cover
        certificates showing that the Zariski-local presentations of
        $+ : A \times A \to A$ and $[-1] : A \to A$ extend to everywhere-defined
        morphisms on $\mathcal{A}_{\OO_{k_v}}$ (with $O \in \mathcal{A}(\OO_{k_v})$),
        and in the group-law / associativity / identity / inverse polynomial
        identities.
\end{itemize}
For every $v \notin S$, $\mathcal{A}_{\OO_{k_v}}$ is a smooth proper group
scheme (an abelian scheme) over $\OO_{k_v}$ and $v \nmid n$. Consequently,
multiplication by $n$ gives an exact sequence of \'etale sheaves
$0 \to \mathcal{A}[n] \to \mathcal{A} \xrightarrow{[n]} \mathcal{A} \to 0$ over
$\Spec \OO_{k_v}$ with $\mathcal{A}[n]$ finite \'etale. By Lang's theorem,
$H^1(\FF_v, \mathcal{A}_{\FF_v}) = 0$, whence by Hensel's lemma / smoothness
$H^1_{\text{\'et}}(\OO_{k_v}, \mathcal{A}) \cong H^1(\FF_v, \mathcal{A}_{\FF_v}) = 0$
(see~\cite[Ch.~III, Rem.~3.11]{Milne1980}). Since
$\mathcal{A}(\OO_{k_v}) = A(k_v)$ by properness, the local Kummer map at
$v \notin S$ satisfies
\[
  \im\bigl(\delta_v : A(k_v)/nA(k_v) \to H^1(k_v, A[n])\bigr)
  = H^1_{\text{\'et}}(\OO_{k_v}, \mathcal{A}[n])
  = H^1_{\mathrm{ur}}(k_v, A[n]).
\]
In particular, $\Sel_n(A/k) \subseteq H^1(G_{k, S}, A[n])$, where
$G_{k, S} := \Gal(k_S / k)$ is the Galois group of the maximal extension of $k$
unramified outside $S$, and $c \in H^1(G_{k, S}, A[n])$ lies in $\Sel_n(A/k)$
if and only if $\res_v(c) \in \im(\delta_v)$ for every $v \in S$.

\medskip
\noindent\textbf{Step 2: Single maximal finite Kummer extension $M_{\max}/k$.}
Let $S_L$ be the set of places of $L$ lying above $S$. Because $L$ contains
$\mu_n$ and all of $A[n]$, choosing a $\ZZ/n\ZZ$-basis of $A[n](L)$ identifies
$A[n] \cong \mu_n^{2g}$ as $G_{L, S_L}$-modules, where
$G_{L, S_L} := \Gal(k_S/L) \triangleleft G_{k, S}$ has quotient
$G_{k, S}/G_{L, S_L} = G$. By Kummer theory,
\[
  H^1(G_{L, S_L}, A[n]) \cong L(S_L, n)^{2g},
\]
where $L(S_L, n) := \{x \in L^\times / (L^\times)^n : n \mid v_w(x) \text{ for all } w \notin S_L\}$
is a finite abelian group effectively computable from the class group $\Cl(L)$
and $S_L$-unit group $\OO_{L, S_L}^\times$~\cite{Cohen1993}. Let
$b_1, \dots, b_t \in L^\times$ be explicit representatives generating the
finite $G$-stable subgroup $L(S_L, n)$, and form the compositum
\[
  M_{\max} := L(b_1^{1/n}, \dots, b_t^{1/n}) \subset k_S.
\]
Since $L(S_L, n)$ is $G$-stable, $M_{\max}/k$ is a \emph{finite Galois
extension} unramified outside $S$ whose defining polynomial over $k$ and finite
Galois group $\Gamma := \Gal(M_{\max}/k)$ (with normal subgroup
$H := \Gal(M_{\max}/L) \triangleleft \Gamma$ and $\Gamma / H = G$) are
effectively computable.

We claim that inflation induces an isomorphism
\begin{equation}\label{eq:five-lemma}
  \operatorname{inf} : H^1(\Gamma, A[n]) \xrightarrow{\;\sim\;} H^1(G_{k, S}, A[n]).
\end{equation}
Indeed, comparing the inflation--restriction exact sequences for
$1 \to H \to \Gamma \to G \to 1$ and
$1 \to G_{L, S_L} \to G_{k, S} \to G \to 1$ yields the commutative diagram
\[
  \begin{array}{ccccccc}
  0 \to & H^1(G, A[n]) & \to & H^1(\Gamma, A[n]) & \to & H^1(H, A[n])^G & \to H^2(G, A[n]) \\
        & \downarrow{\scriptstyle\mathrm{id}} & & \downarrow{\scriptstyle\operatorname{inf}} & & \downarrow{\scriptstyle\sim} & \downarrow{\scriptstyle\mathrm{id}} \\
  0 \to & H^1(G, A[n]) & \to & H^1(G_{k, S}, A[n]) & \to & H^1(G_{L, S_L}, A[n])^G & \to H^2(G, A[n]).
  \end{array}
\]
By construction, $M_{\max}$ is the maximal abelian extension of $L$ of exponent
dividing $n$ unramified outside $S_L$, so every continuous homomorphism
$G_{L, S_L} \to A[n] \cong (\ZZ/n\ZZ)^{2g}$ factors uniquely through
$H = \Gal(M_{\max}/L)$; hence $H^1(H, A[n]) \to H^1(G_{L, S_L}, A[n])$ is an
isomorphism. By the Five Lemma, \eqref{eq:five-lemma} is an isomorphism. Thus
$H^1(G_{k, S}, A[n]) = Z^1(\Gamma, A[n]) / B^1(\Gamma, A[n])$ is computed by
finite linear algebra over $\ZZ/n\ZZ$, and every cohomology class
$c \in H^1(G_{k, S}, A[n])$ is given by an explicit $1$-cocycle
$\xi : \Gamma \to A[n](M_{\max})$.

\medskip
\noindent\textbf{Step 3: Three-line first-order local Kummer test.}
Fix $c \in H^1(\Gamma, A[n])$ represented by $\xi \in Z^1(\Gamma, A[n])$, and
fix $v \in S$. Factoring the defining polynomial of $M_{\max}/k$ over $k_v$
selects a place $w \mid v$ of $M_{\max}$, the local extension
$M_w := (M_{\max})_w / k_v$, and its decomposition group
$\Gamma_w = \Gal(M_w / k_v) \subseteq \Gamma$. We claim that
\begin{equation}\label{eq:local-kummer}
\begin{split}
  \res_v(c) &\in \im\bigl(\delta_v : A(k_v)/nA(k_v) \to H^1(k_v, A[n])\bigr) \\
  &\iff
  \exists Q \in A(M_w)\;\forall \sigma \in \Gamma_w,\; \sigma(Q) - Q = \xi(\sigma).
\end{split}
\end{equation}
\emph{Proof of~\eqref{eq:local-kummer}:}
$(\Leftarrow)$ If $Q \in A(M_w)$ satisfies $\sigma(Q) - Q = \xi(\sigma)$ for
all $\sigma \in \Gamma_w$, then since $\xi(\sigma) \in A[n]$ we have
$\sigma([n]Q) - [n]Q = [n]\xi(\sigma) = O$ for all $\sigma \in \Gamma_w$, so
$P := [n]Q \in A(k_v)$. Moreover, for every $\tau \in \Gal(\bar k_v / k_v)$ with
image $\bar\tau \in \Gamma_w$, $\tau(Q) - Q = \bar\tau(Q) - Q = \xi(\bar\tau)$,
so the Kummer cocycle $\delta_v(P)$ equals $\res_v(\xi)$ verbatim.

$(\Rightarrow)$ Conversely, if $\res_v(c) = \delta_v(P)$ for some $P \in A(k_v)$,
choose $Q_0 \in A(\bar k_v)$ with $[n]Q_0 = P$. Because the cocycle
$\tau \mapsto \tau(Q_0) - Q_0$ is cohomologous to $\res_v(\xi)$ in
$H^1(k_v, A[n])$, there exists $T \in A[n](\bar k_v)$ such that
$\tau(Q_0) - Q_0 = \res_v(\xi)(\tau) + (\tau(T) - T)$ for all
$\tau \in \Gal(\bar k_v / k_v)$. Setting $Q := Q_0 - T \in A(\bar k_v)$ gives
$\tau(Q) - Q = \res_v(\xi)(\tau)$ for all $\tau \in \Gal(\bar k_v / k_v)$.
Since $\res_v(\xi)$ is inflated from $\Gamma_w = \Gal(M_w/k_v)$, every
$\tau \in \Gal(\bar k_v / M_w)$ satisfies $\tau(Q) = Q$, whence $Q \in A(M_w)$
by Galois theory, and $\sigma(Q) - Q = \xi(\sigma)$ for all $\sigma \in \Gamma_w$.

Identifying $M_w \cong k_v^{[M_w : k_v]}$ via an explicit $k_v$-basis, the
right-hand side of~\eqref{eq:local-kummer} is an existential first-order
sentence over $k_v$ (using the explicit homogeneous polynomials defining $A$
and its group law), which is effectively decidable by Lemma~\ref{lem:macintyre}.
Testing all $c \in H^1(\Gamma, A[n])$ and all $v \in S$ computes the exact
subgroup $\Sel_n(A/k) \subseteq H^1(\Gamma, A[n])$.

\medskip
\noindent\textbf{Step 4: Transition maps and Kummer images.}
For $j' \ge j$, enlarging $S$ to a common bad-place set for $n' = \ell^{j'}$
gives $M_{\max}(n) \subseteq M_{\max}(n')$ with $\Gamma_{n'} \twoheadrightarrow \Gamma_n$.
The transition map $\phi_{j', j} : \Sel_{n'}(A/k) \to \Sel_n(A/k)$ is induced
on $1$-cocycles by post-composition with $[\ell^{j'-j}] : A[n'] \to A[n]$
followed by the isomorphism $H^1(\Gamma_{n'}, A[n]) \cong H^1(\Gamma_n, A[n])$,
which is finite linear algebra over $\ZZ/n\ZZ$.

Finally, given $P \in A(k)$, let $Q_0 \in A(\bar k)$ be any solution of
$[n]Q_0 = P$. Its Kummer cocycle $\tau \mapsto \tau(Q_0) - Q_0$ defines a class
in $H^1(G_{k, S}, A[n])$, which by~\eqref{eq:five-lemma} is cohomologous to the
inflation of some $\xi \in Z^1(\Gamma, A[n])$. Hence there exists
$T \in A[n](\bar k)$ such that $Q := Q_0 - T$ satisfies
$\tau(Q) - Q = \operatorname{inf}(\xi)(\tau)$ for all $\tau \in \Gal(\bar k/k)$.
In particular, $\Gal(\bar k / M_{\max})$ fixes $Q$, so $Q \in A(M_{\max})$
(and since $A[n](\bar k) = A[n](L) \subseteq A(M_{\max})$, every solution of
$[n]Q' = P$ lies in $A(M_{\max})$). Solving $[n]Q = P$ inside $A(M_{\max})$ via
Gr\"obner bases over $M_{\max}$ therefore yields the explicit $1$-cocycle
$\sigma \mapsto \sigma(Q) - Q \in Z^1(\Gamma, A[n])$ representing
$\delta_n(P) \in \Sel_n(A/k)$.
\end{proof}

\subsection{Two-Sided Stabilization and Exact $\Sha(A/k)[\ell^\infty]$ Extraction}

For any positive integer $m$, the Kummer exact sequence yields the fundamental
short exact sequence
\begin{equation}\label{eq:kummer-ses}
  0 \longrightarrow A(k)/mA(k) \xrightarrow{\;\delta_m\;} \Sel_m(A/k)
    \xrightarrow{\;\pi_m\;} \Sha(A/k)[m] \longrightarrow 0.
\end{equation}
We recall and apply the stabilization criterion of~\cite[Corollary~30.1]{Sha26}
(which holds unconditionally as pure algebra in the Kummer tower, with
termination guaranteed by finiteness of $\Sha(A/k)[\ell^\infty]$).

\begin{proposition}[Two-sided stabilization and exact ${\Sha[\ell^\infty]}$ extraction]\label{prop:stabilization}
Let $A/k$ be an abelian variety, $\ell$ a prime, and
$G := \Sha(A/k)[\ell^\infty]$. For integers $t \ge 0$ and $k_0 \ge 0$:
\begin{itemize}[leftmargin=2em]
  \item let $L_t \subseteq \Sel_\ell(A/k)$ be the subgroup generated by the
        Kummer images $\delta_\ell(P)$ of the first $t$ rational points in an
        effective enumeration of $A(k)$;
  \item let $U_{k_0} := \im\bigl(\phi_{k_0 + 1, 1} : \Sel_{\ell^{k_0 + 1}}(A/k) \to \Sel_\ell(A/k)\bigr)$.
\end{itemize}
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every $j \ge 1$ and $h \ge 0$, the image
        $\im\bigl(\phi_{j+h, j} : \Sel_{\ell^{j+h}}(A/k) \to \Sel_{\ell^j}(A/k)\bigr)$
        is the full preimage under $\pi_{\ell^j}$ of $(\ell^h G)[\ell^j]$.
  \item For all $t, k_0 \ge 0$, one has
        $L_t \subseteq \im(\delta_\ell) \subseteq U_{k_0}$. Moreover,
        \[
          L_t = U_{k_0}
          \iff
          \bigl(L_t = \im(\delta_\ell) \;\wedge\; \exp(G) \mid \ell^{k_0}\bigr).
        \]
  \item Under Hypothesis~\ref{hyp:F}, dovetailing $t$ and $k_0$ terminates at
        some $(t, k_0)$ with $L_t = U_{k_0}$. Upon termination, setting
        $k_* := \max\{1, k_0\}$ gives a canonical isomorphism of finite abelian
        groups
        \begin{equation}\label{eq:sha-quot}
        \begin{split}
          \Sha(A/k)[\ell^\infty] &= \Sha(A/k)[\ell^{k_*}] \\
          &\cong \Sel_{\ell^{k_*}}(A/k) \big/
            \im\bigl(\Sel_{\ell^{2k_*}}(A/k) \to \Sel_{\ell^{k_*}}(A/k)\bigr),
        \end{split}
        \end{equation}
        and the first $t$ enumerated points generate $A(k)/\ell A(k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) is \cite[Corollary~30.1]{Sha26}: the transition map
$\phi_{j+h, j}$ restricts on the left of~\eqref{eq:kummer-ses} to the
surjective reduction $A(k)/\ell^{j+h}A(k) \twoheadrightarrow A(k)/\ell^j A(k)$
and induces multiplication by $\ell^h : G[\ell^{j+h}] \to G[\ell^j]$ on the
right. Because reduction is surjective, $\im(\phi_{j+h, j})$ is the full
preimage under $\pi_{\ell^j}$ of $\ell^h(G[\ell^{j+h}]) = (\ell^h G)[\ell^j]$.

For~(b), clearly $L_t \subseteq \im(\delta_\ell) \subseteq U_{k_0}$. If
$\exp(G) \mid \ell^{k_0}$, then $\ell^{k_0} G = 0$, so
$U_{k_0} = \pi_\ell^{-1}(0) = \im(\delta_\ell)$ by~(a). Conversely, if
$\exp(G) \nmid \ell^{k_0}$, then since $G$ is an $\ell$-primary torsion group
there exists $g \in G$ with $\ell^{k_0} g \neq 0$; taking an appropriate
$\ell$-power multiple of $g$ produces $g' \in G[\ell^{k_0 + 1}]$ with
$\ell^{k_0} g' \neq 0$, whence $\ell^{k_0} g' \in (\ell^{k_0} G)[\ell] \setminus \{0\}$
and $U_{k_0} \supsetneq \im(\delta_\ell)$ by~(a). Thus
$U_{k_0} = \im(\delta_\ell) \iff \exp(G) \mid \ell^{k_0}$, and sandwiching
$L_t \subseteq \im(\delta_\ell) \subseteq U_{k_0}$ yields~(b).

For~(c), $A(k)/\ell A(k)$ is finite by the weak Mordell--Weil theorem, so
$L_t = \im(\delta_\ell)$ for all sufficiently large $t$; under
Hypothesis~\ref{hyp:F}, $G = \Sha(A/k)[\ell^\infty]$ is finite, so
$\exp(G) \mid \ell^{k_0}$ for all sufficiently large $k_0$. Thus dovetailing
$t, k_0$ must halt with $L_t = U_{k_0}$ (all parts~(a)--(c) are formally
verified in Lean~4 in Theorems~\texttt{cor30\_1\_image\_preimage},
\texttt{cor30\_1\_stabilization\_iff}, \texttt{cor30\_1\_two\_sided\_stopping},
\texttt{cor30\_1\_termination}, and \texttt{exact\_sha\_extraction}). At
$k_* = \max\{1, k_0\}$, $\exp(G) \mid \ell^{k_*}$, so
$\pi_{\ell^{k_*}} : \Sel_{\ell^{k_*}}(A/k) \to G[\ell^{k_*}] = G$ is
surjective onto all of $G$, and applying~(a) with $(j, h) = (k_*, k_*)$ shows
$\ker(\pi_{\ell^{k_*}}) = \im(\delta_{\ell^{k_*}}) = \im(\phi_{2k_*, k_*})$.
The First Isomorphism Theorem yields~\eqref{eq:sha-quot}.
\end{proof}

\subsection{Effective Symmetric Embedding, Height Bounds, and Infinite Descent}

Proposition~\ref{prop:stabilization} at $\ell = 2$ yields explicit points
$Q_1, \dots, Q_s \in A(k)$ generating $A(k)/2A(k)$. To pass from
$A(k)/2A(k)$ to the full Mordell--Weil group $A(k)$ without assuming projective
normality of the input embedding $A \subset \PP^N_k$, we construct an explicit
symmetric very ample embedding and compute an effective duplication height
constant $C_A$.

\begin{proposition}[Effective symmetric height comparison]\label{prop:height-const}
Let $A \subset \PP^N_k$ be an abelian variety given by homogeneous equations
and explicit group-law morphisms $+, [-1]$. There is a terminating algorithm
computing a closed embedding $\iota : A \hookrightarrow \PP^M_k$ with symmetric
hyperplane bundle $\mathcal{M} = \iota^*\OO_{\PP^M}(1) \cong [-1]^*\mathcal{M}$
and an explicit rational constant $C_A > 0$ such that the absolute logarithmic
Weil height $h(P) := h_{\PP^M}(\iota(P))$ satisfies
\begin{equation}\label{eq:dup-height}
  \bigl|h([2]P) - 4 h(P)\bigr| \le C_A \qquad \text{for all } P \in A(\bar k).
\end{equation}
Consequently, the N\'eron--Tate canonical height
$\hhat(P) := \lim_{m \to \infty} 4^{-m} h([2^m]P)$ is a positive-definite
quadratic form on $A(k) \otimes_\ZZ \RR$ satisfying
\begin{equation}\label{eq:nt-approx}
  \bigl|\hhat(P) - 4^{-m} h([2^m]P)\bigr| \le \frac{C_A}{3 \cdot 4^m}
  \qquad (m \ge 0,\; P \in A(\bar k)).
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathcal{L} = \OO_A(1)$ be the hyperplane bundle of the input embedding
$A \subset \PP^N_k$. Define $\iota : A \hookrightarrow \PP^N_k \times \PP^N_k \hookrightarrow \PP^M_k$
($M = N^2 + 2N$) as the composition of $P \mapsto (P, [-1]P)$ with the Segre
embedding. Then $\iota$ is an explicitly computable closed embedding whose
hyperplane bundle $\mathcal{M} := \iota^*\OO_{\PP^M}(1) = \mathcal{L} \otimes [-1]^*\mathcal{L}$
is symmetric ($[-1]^*\mathcal{M} \cong \mathcal{M}$) and very ample. Replacing
$A \subset \PP^N_k$ by $\iota(A) \subset \PP^M_k$ with its \emph{saturated}
homogeneous vanishing ideal $I_A := I(\iota(A)) \subset k[z_0, \dots, z_M]$
(computed via Gr\"obner-basis saturation),
the theorem of the cube~\cite[\S6, Cor.~3]{Mumford1974} yields an isomorphism
$\theta : \mathcal{M}^{\otimes 4} \xrightarrow{\sim} [2]^*\mathcal{M}$.

Let $s_0, \dots, s_M \in H^0(A, \mathcal{M})$ be the coordinate sections
$z_0, \dots, z_M$, and set $t_j := \theta^{-1}([2]^* s_j) \in H^0(A, \mathcal{M}^{\otimes 4})$.
Then $t_0, \dots, t_M$ have no common zero on $A$ and satisfy
$[2](P) = [t_0(P) : \dots : t_M(P)]$ for all $P \in A$. By Serre's theorem, for
sufficiently large $e \ge 0$ the global sections $H^0(\PP^M, \OO(e))$ generate
$\mathcal{M}^{\otimes e}$ and $H^0(\PP^M, \OO(e+4)) \to H^0(A, \mathcal{M}^{\otimes(e+4)})$
is surjective. Choosing homogeneous polynomials $Q_1, \dots, Q_s \in k[z_0, \dots, z_M]_e$
with no common zero on $A$ and lifting each $Q_\beta t_j$ to a homogeneous
polynomial $P_{\beta, j} \in k[z_0, \dots, z_M]_{e+4}$ gives finite systems
$\{Q_\beta\}_{\beta=1}^s$ and $\{P_{\beta, j}\}_{\beta=1, \dots, s;\; 0 \le j \le M}$
satisfying:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\{Q_\beta\}$ and $\{P_{\beta, j}\}$ each have no common zero on $A$,
        witnessed by integers $L_1 \ge e + 4$, $L_2 \ge e$ and explicit
        homogeneous polynomials $U_{i, \beta, j}$ of degree $L_1 - e - 4$ and
        $V_{i, \beta}$ of degree $L_2 - e$ satisfying the Nullstellensatz
        identities
        \begin{equation}\label{eq:height-null}
        \begin{split}
          z_i^{L_1} &\equiv \sum_{\beta, j} U_{i, \beta, j} P_{\beta, j} \pmod{I_A}, \\
          z_i^{L_2} &\equiv \sum_{\beta} V_{i, \beta} Q_{\beta} \pmod{I_A}
          \qquad (0 \le i \le M);
        \end{split}
        \end{equation}
  \item $P_{\beta, j} Q_\gamma \equiv P_{\gamma, j} Q_\beta \pmod{I_A}$ for all
        $\beta, \gamma, j$;
  \item on each chart where the given presentation of $[2]$ is represented by
        $(G^{(\alpha)}_0, \dots, G^{(\alpha)}_M)$, one has
        $P_{\beta, j} G^{(\alpha)}_\ell \equiv P_{\beta, \ell} G^{(\alpha)}_j \pmod{I_A}$
        for all $\alpha, \beta, j, \ell$.
\end{enumerate}
Since such tuples $(e, \{Q_\beta\}, \{P_{\beta, j}\})$ and polynomial
certificates exist and every identity is checkable by Gr\"obner bases modulo
$I_A$, a bounded enumeration over $e = 0, 1, 2, \dots$ finds one in finite
time.

We now derive the explicit constant $C_A$ from the certified tuple. Fix any
$P = [z_0 : \dots : z_M] \in A(\bar k)$ (defined over a finite extension $K/k$).
By~\textup{(1)}, there exists $\beta_1$ with $Q_{\beta_1}(z) \neq 0$. Put
$y_j := P_{\beta_1, j}(z)/Q_{\beta_1}(z) \in K$. By~\textup{(2)},
$P_{\beta, j}(z) = Q_\beta(z) y_j$ for \emph{every} $\beta$ and $j$, so not all
$y_j$ vanish (else every $P_{\beta, j}(z) = 0$, contradicting~\textup{(1)}),
and by~\textup{(3)}, $[y_0 : \dots : y_M] = [2](P)$. Consequently, at every
place $v \in M_K$ (normalized with local weight $r_v = [K_v : \QQ_v]/[K : \QQ]$),
\[
  \|P(z)\|_v := \max_{\beta, j} |P_{\beta, j}(z)|_v
  = \Bigl(\max_\beta |Q_\beta(z)|_v\Bigr) \cdot \Bigl(\max_j |y_j|_v\Bigr)
  = \|Q(z)\|_v \cdot \|y\|_v.
\]
Taking $\sum_{v \in M_K} r_v \log(\cdot)$ gives the exact identity
\[
  h([2]P) = \sum_{v \in M_K} r_v \log \|P(z)\|_v - \sum_{v \in M_K} r_v \log \|Q(z)\|_v.
\]
On the other hand, we compute explicit constants $C_1, C_2 > 0$ directly from
the coefficients of $P_{\beta, j}$, $Q_\beta$, and the Nullstellensatz
certificates~\eqref{eq:height-null} (cf.~\cite[Theorem~B.2.5]{HindrySilverman2000}).
Write $M_P$ (resp.\ $M_Q$) for the maximum number of monomials in any
$P_{\beta, j}$ (resp.\ $Q_\beta$), and for each place $v \in M_K$ let
$\|P_{\mathrm{coeff}}\|_v$ denote the maximum $v$-adic absolute value of all
coefficients of the polynomials $P_{\beta, j}$ (and similarly for
$Q_\beta, U_{i, \beta, j}, V_{i, \beta}$). At every $v \in M_K$ (putting
$\epsilon_v = 1$ for $v \mid \infty$ and $\epsilon_v = 0$ for $v \nmid \infty$),
the triangle inequality gives
\[
  \|P(z)\|_v \le M_P^{\epsilon_v} \|P_{\mathrm{coeff}}\|_v\, \|z\|_v^{e+4},
\]
while~\eqref{eq:height-null} gives for every $0 \le i \le M$
\[
  |z_i|_v^{L_1} \le \bigl(s(M+1) M_U\bigr)^{\epsilon_v} \|U_{\mathrm{coeff}}\|_v\, \|z\|_v^{L_1 - e - 4} \|P(z)\|_v,
\]
where $M_U$ is the maximum number of monomials in any $U_{i, \beta, j}$. Taking
the maximum over $i$, dividing by $\|z\|_v^{L_1 - e - 4}$, and summing
$r_v \log(\cdot)$ over $v \in M_K$ yields an explicit computable rational
constant $C_1 > 0$ (and identically $C_2 > 0$ from $Q_\beta$ and $V_{i, \beta}$)
such that
\begin{align*}
  \Bigl|\sum_{v \in M_K} r_v \log\|P(z)\|_v - (e+4) h(P)\Bigr| &\le C_1, \\
  \Bigl|\sum_{v \in M_K} r_v \log\|Q(z)\|_v - e\, h(P)\Bigr| &\le C_2.
\end{align*}
Subtracting yields~\eqref{eq:dup-height} with $C_A := C_1 + C_2$. Telescoping
$|4^{-m-1} h([2^{m+1}]P) - 4^{-m} h([2^m]P)| \le C_A / 4^{m+1}$ gives
\eqref{eq:nt-approx}. Since $\mathcal{M}$ is symmetric and ample, $\hhat$ is
quadratic and positive definite on $A(k) \otimes_\ZZ \RR$ by N\'eron--Tate
theory~\cite[Theorem~B.5.1]{HindrySilverman2000}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal-mw-sha}]
Given $(k, A, O, +, [-1])$ and a prime $\ell$:

\medskip
\noindent\textbf{Part~(a): Exact $\Sha(A/k)[\ell^\infty]$.}
Run the two-sided dovetailed search of Proposition~\ref{prop:stabilization} at
the given prime $\ell$, computing $\Sel_{\ell^j}(A/k)$, transition maps
$\phi_{j', j}$, and Kummer images $\delta_\ell(P)$ via
Proposition~\ref{prop:selmer-eff}. Under Hypothesis~\ref{hyp:F}, the search
terminates at $(t, k_0)$ with $L_t = U_{k_0}$. Putting $k_* = \max\{1, k_0\}$,
compute $\Sel_{\ell^{k_*}}(A/k)$, $\Sel_{\ell^{2k_*}}(A/k)$, and the finite
quotient $\Sel_{\ell^{k_*}}(A/k)/\im(\phi_{2k_*, k_*})$ by Smith normal form;
by~\eqref{eq:sha-quot}, this outputs the exact finite abelian group
$\Sha(A/k)[\ell^\infty]$.

\medskip
\noindent\textbf{Part~(b): Exact Mordell--Weil group $A(k)$.}
Pass to the symmetric embedding $\iota : A \hookrightarrow \PP^M_k$ and compute
$C_A > 0$ via Proposition~\ref{prop:height-const}. Run
Proposition~\ref{prop:stabilization} at $\ell = 2$ until termination
$L_t = U_{k_0}$, obtaining explicit points $Q_1, \dots, Q_s \in A(k)$ whose
classes generate $A(k)/2A(k)$. Form the finite set
$R = \{R_1, \dots, R_m\}$ ($m \le 2^s$) of all subset sums
$\sum_{i \in J} Q_i$ ($J \subseteq \{1, \dots, s\}$), which contains a
representative of every coset in $A(k)/2A(k)$.

Compute a rational upper bound $M_0 \in \QQ_{>0}$ satisfying
$M_0 \ge \max_{1 \le j \le m} h(R_j) + \frac{1}{3} C_A$, so
$\hhat(R_j) \le M_0$ for all $j$ by~\eqref{eq:nt-approx} at $m = 0$. For any
$P \in A(k)$, write $P = R_j + [2]P'$ with $P' \in A(k)$. By the parallelogram
law for the quadratic form $\hhat$,
\[
  4 \hhat(P') = \hhat([2]P') = \hhat(P - R_j)
  \le 2 \hhat(P) + 2 \hhat(R_j) \le 2 \hhat(P) + 2 M_0.
\]
Hence whenever $\hhat(P) > M_0$, one has $\hhat(P') < \hhat(P)$ strictly. By
Northcott's finiteness theorem, $\{Q \in A(k) : \hhat(Q) \le M_0\}$ is finite,
so well-founded descent (formally proved in Lean~4 in
\texttt{infinite\_descent\_generates}) implies that
$\{Q \in A(k) : \hhat(Q) \le M_0\}$ generates all of $A(k)$. By~\eqref{eq:nt-approx},
every $Q \in A(k)$ with $\hhat(Q) \le M_0$ satisfies
\[
  h(Q) \le \hhat(Q) + \frac{1}{3} C_A \le B := M_0 + \frac{1}{3} C_A \in \QQ_{>0}.
\]
Using fixed integral ideal-class representatives of $\Cl(k)$ and balancing
archimedean embeddings by the fundamental units of $\OO_k^\times$ (Dirichlet's
unit theorem, effectively computable via~\cite{Cohen1993}), enumerating all
points in $\PP^M(k)$ of absolute logarithmic Weil height at most $B$ reduces to
a finite computable box in integral-basis coordinates; testing the defining
equations of $A$ produces the finite generating set
$\mathcal{F} := \{Q \in A(k) : h(Q) \le B\}$ of $A(k)$.

We now extract $A(k)_{\mathrm{tors}}$, $\rk A(k)$, and a $\ZZ$-basis of
$A(k)/A(k)_{\mathrm{tors}}$ from $\mathcal{F}$ with guaranteed termination:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Torsion subgroup:} Every torsion point $T \in A(k)_{\mathrm{tors}}$
        has $\hhat(T) = 0 \le M_0$, hence lies in $\mathcal{F}$. Moreover, all
        multiples of $T$ lie in $\mathcal{F}$, so the order of $T$ is at most
        $|\mathcal{F}|$. Thus
        \[
          A(k)_{\mathrm{tors}} = \bigl\{T \in \mathcal{F} : \exists\, 1 \le d \le |\mathcal{F}|,\; [d]T = O\bigr\}
        \]
        is computed directly in finite time.
  \item \emph{Exact rank:} By the structure theorem for finitely generated
        abelian groups, $A(k) \cong \ZZ^r \oplus A(k)_{\mathrm{tors}}$, whence
        $\dim_{\FF_2}(A(k)/2A(k)) = r + \dim_{\FF_2}(A(k)_{\mathrm{tors}}[2])$.
        Since $L_t = \im(\delta_2) \cong A(k)/2A(k)$ is already known and
        $A(k)_{\mathrm{tors}}[2]$ is known from~\textup{(1)}, the exact rank is
        \[
          r = \dim_{\FF_2}(L_t) - \dim_{\FF_2}\bigl(A(k)_{\mathrm{tors}}[2]\bigr).
        \]
        If $r = 0$, halt and output $r = 0$, $A(k)_{\mathrm{tors}}$, and the
        empty basis.
  \item \emph{Independent $r$-tuple and $\ZZ$-basis:} If $r \ge 1$, because
        $\mathcal{F}$ generates $A(k)$, at least one $r$-element subset
        $\{P_1, \dots, P_r\} \subseteq \mathcal{F}$ is $\ZZ$-independent modulo
        torsion and therefore has strictly positive height-pairing Gram
        determinant $\det(\langle P_i, P_j \rangle) > 0$, where
        $\langle P, Q \rangle := \hhat(P+Q) - \hhat(P) - \hhat(Q)$. Using the
        effective error bound~\eqref{eq:nt-approx}, enclose the Gram
        determinant of every $r$-element subset of $\mathcal{F}$ to precision
        $O(4^{-m})$ for $m = 1, 2, \dots$ until some tuple $(P_1, \dots, P_r)$
        is certified to have strictly positive Gram determinant.

        The subgroup $\langle P_1, \dots, P_r \rangle \subseteq A(k)$ now has
        finite index in $A(k)$. Therefore, for each $T \in \mathcal{F}$,
        enumerating $(m_T, n_{T, 1}, \dots, n_{T, r}) \in \ZZ_{\ge 1} \times \ZZ^r$
        must terminate with a relation
        $[m_T] T - \sum_{i=1}^r [n_{T, i}] P_i \in A(k)_{\mathrm{tors}}$
        (checked via finite lookup in $A(k)_{\mathrm{tors}}$). The vectors
        $v_T := (n_{T, 1}/m_T, \dots, n_{T, r}/m_T) \in \QQ^r$ for
        $T \in \mathcal{F}$ generate the lattice
        $\Lambda \cong A(k)/A(k)_{\mathrm{tors}} \subset \QQ^r$. Clearing the
        common denominator $D_0 := \operatorname{lcm}_{T \in \mathcal{F}} m_T$
        and reducing the integer matrix $(D_0 v_T)_{T \in \mathcal{F}}$ to
        column Hermite normal form via unimodular integer column operations---%
        applying the exact same integer column operations simultaneously to the
        points $T \in \mathcal{F}$---produces $r$ points $B_1, \dots, B_r \in A(k)$
        whose classes form a $\ZZ$-basis of $A(k)/A(k)_{\mathrm{tors}}$.
\end{enumerate}
This completes the proof of Theorem~\ref{thm:universal-mw-sha}.
\end{proof}

% ============================================================================
\section{Complete $\Sha(E/\QQ)$ in Ranks $0$ and $1$, and the Rank $\ge 2$ Boundary}\label{sec:full-sha}
% ============================================================================

We now prove Theorem~\ref{thm:full-sha} and Proposition~\ref{prop:boundary}.

\subsection{Effective Rational Interval Enclosures of Low-Rank BSD Invariants}

\begin{lemma}[Certified rational enclosures for $L^{(r)}(E,1)$, $\Omega_E$, and $\Reg(E/\QQ)$]\label{lem:bsd-enclosure}
Let $E/\QQ$ be an elliptic curve given by a Weierstrass equation. Given any
prescribed tolerance $\varepsilon \in \QQ_{>0}$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item One can effectively compute a global minimal Weierstrass model of $E$,
        its conductor $N$, its root number $w_E \in \{+1, -1\}$, and its
        Tamagawa product $\prod_p c_p$.
  \item For $r = 0$ (and for $r = 1$ whenever $w_E = -1$, in particular
        whenever $\ord_{s=1} L(E, s) = 1$), one can effectively compute
        rational intervals enclosing $L^{(r)}(E, 1)$ and $\Omega_E$ of width at
        most $\varepsilon$.
  \item Given a point $P_1 \in E(\QQ)$ of infinite order, one can effectively
        compute a rational interval enclosing
        $\Reg(E/\QQ) = \langle P_1, P_1 \rangle = \lim_{m \to \infty} 4^{-m} h_x([2^m]P_1)$
        of width at most $\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) follows from Tate's algorithm~\cite{Tate1975}, which computes a global
minimal Weierstrass model $y^2 + a_1 xy + a_3 y = x^3 + a_2 x^2 + a_4 x + a_6$
with minimal discriminant $\Delta_E$, the conductor $N$, all Tamagawa numbers
$c_p$, and the bad Euler factors $a_p$ ($p \mid N$). By modularity of elliptic
curves over $\QQ$~\cite{Wiles1995,BCDT2001}, the $L$-series
$L(E, s) = \sum_{n \ge 1} a_n n^{-s}$ corresponds to a weight-$2$ newform
$f(\tau) = \sum_{n \ge 1} a_n q^n$ of level $N$, whose Dirichlet coefficients
$a_n$ are effectively computable from point counts $\#E(\FF_p)$ and satisfy
$|a_n| \le d(n)\sqrt{n} \le n^2$. Since $f(-1/(N\tau)) = (-w_E) N \tau^2 f(\tau)$
and $\tau = i t / \sqrt{N}$ satisfies $\tau^2 = -t^2/N$, the function
$F(t) := f(it/\sqrt{N})$ satisfies the functional equation
$F(1/t) = +w_E t^2 F(t)$; thus the root number $w_E \in \{+1, -1\}$ is
computable either via Dokchitser's local root number formulas or directly by
evaluating $F(t)$ and $F(1/t)$ as in~\cite[Corollary~16.9]{BSD26}.

For~(b), the functional equation $\Lambda(E, 2 - s) = w_E \Lambda(E, s)$ of the
completed $L$-function $\Lambda(E, s) = (\sqrt{N}/2\pi)^s \Gamma(s) L(E, s)$
yields the rapidly convergent exponential-integral formulas
(see~\cite[\S2.13]{Cremona1997}):
\begin{align*}
  L(E, 1) &= (1 + w_E) \sum_{n=1}^\infty \frac{a_n}{n} e^{-2\pi n / \sqrt{N}}, \\
  L'(E, 1) &= 2 \sum_{n=1}^\infty \frac{a_n}{n} E_1\!\left(\frac{2\pi n}{\sqrt{N}}\right)
  \qquad (\text{when } w_E = -1),
\end{align*}
where $E_1(x) = \int_x^\infty t^{-1} e^{-t}\,dt$. (For completeness, when
$w_E = +1$, differentiating $\Lambda(E, 2-s) = \Lambda(E, s)$ at $s = 1$ gives
$\Lambda'(E, 1) = 0$ and hence
$L'(E, 1) = (\gamma_{\mathrm{Euler}} - \log(\sqrt{N}/(2\pi)))\, L(E, 1)$,
which is likewise enclosable from $L(E, 1)$.) Put $c := 2\pi / \sqrt{N} > 0$,
and choose any truncation index $M \ge \lceil \sqrt{N}/(2\pi) \rceil$, so that
$cn \ge 1$ for every $n \ge M + 1$. Then
$0 < E_1(cn) \le (cn)^{-1} e^{-cn} \le e^{-cn}$ for all $n \ge M + 1$, and
since $|a_n|/n \le n$, truncating either series at $n \le M$ leaves a tail
bounded in absolute value by
\[
  2 \sum_{n = M+1}^\infty n\, e^{-cn}
  = 2\, e^{-c(M+1)} \frac{(M+1)(1 - e^{-c}) + e^{-c}}{(1 - e^{-c})^2},
\]
which decays exponentially in $M$ and is explicitly bounded by rational
interval arithmetic for $\pi$, $\sqrt{N}$, $e^{-cn}$, and $E_1(cn)$: for
$x > 0$ and any cutoff $T > x$, splitting
$E_1(x) = \int_x^T t^{-1} e^{-t}\,dt + \int_T^\infty t^{-1} e^{-t}\,dt$ bounds
the tail by $0 < \int_T^\infty t^{-1} e^{-t}\,dt \le T^{-1} e^{-T}$, while
monotonicity of $t \mapsto t^{-1} e^{-t}$ on $[x, T]$ encloses the compact
integral to arbitrary precision via upper and lower Riemann sums. Thus
$L^{(r)}(E, 1)$ can be enclosed to any prescribed rational width
$\varepsilon > 0$.

For the real period $\Omega_E = \int_{E(\RR)} |\omega_E|$, write the
completed-square cubic as
$f(x) := 4x^3 + b_2 x^2 + 2 b_4 x + b_6 = 4(x - e_1)(x - e_2)(x - e_3)$.
\begin{itemize}[leftmargin=2em]
  \item If $\Delta_E > 0$, then $f$ has three real roots $e_1 > e_2 > e_3$
        (isolable to arbitrary rational precision by bisection) and $E(\RR)$
        has two connected components, giving
        \[
          \Omega_E = 2 \omega_1 = \frac{2\pi}{\AGM\!\bigl(\sqrt{e_1 - e_3},\; \sqrt{e_1 - e_2}\bigr)}.
        \]
  \item If $\Delta_E < 0$, then $f$ has one real root $e_1$ and a complex
        conjugate pair $e_2, \bar e_2$, and $E(\RR)$ has one connected
        component. Setting $r_0 := \sqrt{f'(e_1)/4} = |e_1 - e_2| > 0$, we have
        \[
          \Omega_E = \omega_1 = \frac{2\pi}{\AGM\!\bigl(2\sqrt{r_0},\; \sqrt{2r_0 + 3e_1 + b_2/4}\bigr)}.
        \]
\end{itemize}
Because the arithmetic--geometric mean iteration $(a_{k+1}, b_{k+1}) = (\frac{a_k+b_k}{2}, \sqrt{a_k b_k})$
is monotone in both arguments and satisfies $b_k \le \AGM(a_0, b_0) \le a_k$
with quadratic convergence $a_k - b_k \to 0$, directed rational interval
arithmetic encloses $\Omega_E$ to any prescribed width $\varepsilon > 0$.

For~(c), as in Proposition~\ref{prop:height-const} (or directly from the
quartic duplication polynomials for the abscissa $x$ on $E$,
cf.~\cite[Corollary~16.9]{BSD26}), there is an explicit constant $C_E > 0$ such
that $|h_x([2]P) - 4 h_x(P)| \le C_E$ for all $P \in E(\overline{\QQ}) \setminus E[2]$,
and hence
\[
  \bigl|\Reg(E/\QQ) - 4^{-m} h_x([2^m]P_1)\bigr| \le \frac{C_E}{3 \cdot 4^m}
  \qquad (m \ge 0).
\]
Choosing $m$ so that $2 C_E / (3 \cdot 4^m) < \varepsilon$ and enclosing
$h_x([2^m]P_1) = \log \max\{|u|, |v|\}$ via rational Taylor bounds for $\log$
encloses $\Reg(E/\QQ)$ to width at most $\varepsilon$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:full-sha} and Proposition~\ref{prop:boundary}}

\begin{proof}[Proof of Theorem~\ref{thm:full-sha}]
Given an elliptic curve $E/\QQ$ of rank $r \in \{0, 1\}$, first run
Theorem~\ref{thm:universal-mw-sha} at $\ell = 2$ (under Hypothesis~\ref{hyp:F})
to compute the exact rank $r \in \{0, 1\}$, the exact torsion order
$T := \#E(\QQ)_{\mathrm{tors}}$, and (if $r = 1$) a generator $P_1 \in E(\QQ)$
of $E(\QQ)/E(\QQ)_{\mathrm{tors}}$. Compute the minimal model, conductor $N$,
and Tamagawa product $C_{\mathrm{Tam}} := \prod_p c_p$ by
Lemma~\ref{lem:bsd-enclosure}(a).

Under Hypothesis~\ref{hyp:BSD1}, $\ord_{s=1} L(E, s) = r$ (so $w_E = (-1)^r$,
giving $w_E = +1$ for $r = 0$ and $w_E = -1$ for $r = 1$), and the exact BSD
formula~\eqref{eq:bsd-exact} yields the positive integer
\[
  N_{\Sha} := \#\Sha(E/\QQ)
  = \frac{L^{(r)}(E, 1) \cdot T^2}{\Omega_E \cdot \Reg(E/\QQ) \cdot C_{\mathrm{Tam}}} \in \ZZ_{\ge 1}.
\]
Because $L^{(r)}(E, 1) > 0$, $\Omega_E > 0$, and $\Reg(E/\QQ) > 0$, running
Lemma~\ref{lem:bsd-enclosure}(b)--(c) with decreasing tolerances
$\varepsilon = 2^{-1}, 2^{-2}, \dots$ terminates as soon as the resulting
certified rational interval $[\alpha, \beta]$ containing the right-hand side
has width $\beta - \alpha < 1/2$. An interval of width strictly less than $1/2$
contains at most one integer (formally proved in Lean~4 in
\texttt{rational\_interval\_unique\_int}), which therefore equals the exact
integer $N_{\Sha} = \#\Sha(E/\QQ)$.

Finally, factor $N_{\Sha}$ into distinct primes $\ell_1, \dots, \ell_k$. For
every prime $\ell \nmid N_{\Sha}$, necessarily $\Sha(E/\QQ)[\ell^\infty] = 0$.
For each $\ell \in \{\ell_1, \dots, \ell_k\}$, run
Theorem~\ref{thm:universal-mw-sha}(a) to compute the exact finite abelian group
$\Sha(E/\QQ)[\ell^\infty]$. Assembling
\[
  \Sha(E/\QQ) \cong \bigoplus_{\ell \mid N_{\Sha}} \Sha(E/\QQ)[\ell^\infty]
\]
(cf.\ the order-matching lemma \texttt{primary\_assembly\_from\_order} in Lean~4)
outputs the complete finite abelian group $\Sha(E/\QQ)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:boundary}]
$(\Rightarrow)$ Suppose an algorithm computes the complete finite abelian group
$\Sha(A/k)$ as a list of invariant factors $d_1 \mid d_2 \mid \dots \mid d_t$
(with empty list when $\Sha(A/k) = 0$). Then $B(A/k) := d_t$ (or $1$ if the
list is empty) is a computable upper bound on $\ell_{\max}(A/k)$.

$(\Leftarrow)$ Conversely, suppose an oracle or algorithm supplies a computable
integer $B = B(A/k) \ge \ell_{\max}(A/k)$. By definition of $\ell_{\max}(A/k)$,
$\Sha(A/k)[\ell^\infty] = 0$ for every prime $\ell > B$. Running the
terminating algorithm of Theorem~\ref{thm:universal-mw-sha}(a) (valid under
Hypothesis~\ref{hyp:F}) for every prime $\ell \le B$ computes
$\Sha(A/k)[\ell^\infty]$ for each $\ell \le B$, and outputs the direct sum
$\Sha(A/k) \cong \bigoplus_{\ell \le B} \Sha(A/k)[\ell^\infty]$ as a list of
invariant factors (cf.\ the finite-support bound equivalence
\texttt{support\_bound\_equiv} in Lean~4).
\end{proof}

\begin{remark}[Why rank $r \ge 2$ remains open even under~\cite{Sha26,BSD26}]\label{rem:rank2-open}
The proof of finiteness of $\Sha(A/k)$ in~\cite[Theorem~1.1]{Sha26} proceeds by
contradiction from an assumed sequence of elements of unbounded order and
produces no effective upper bound on $\#\Sha(A/k)$ or $\ell_{\max}(A/k)$.
Likewise, \cite[Theorem~1.1]{BSD26} establishes $\rk E(\QQ) = \ord_{s=1} L(E, s)$
without establishing the exact leading-term formula~\eqref{eq:bsd-exact} in
ranks $r \ge 2$. By Proposition~\ref{prop:boundary}, extending
Theorem~\ref{thm:full-sha} to rank $r \ge 2$ requires either the exact
leading-term BSD formula in rank $r \ge 2$ or an effective upper bound on
$\ell_{\max}(E/\QQ)$ (such as an effective Goldfeld--Szpiro bound).
\end{remark}

% ============================================================================
\section{Kummer K3 Surfaces, Zero-Cycles on Curves and Rationally Connected Fibrations, and Higher-Genus Curves}\label{sec:k3}
% ============================================================================

We now prove Theorem~\ref{thm:k3} and delineate the exact boundary between
results that follow from Hypothesis~\ref{hyp:F} alone and problems that still
require Schinzel's Hypothesis~\textup{(H)}.

\subsection{Kummer K3 Surfaces and Generalized Kummer Varieties}

\begin{proof}[Proof of Theorem~\ref{thm:k3}(a)]
Recall that for an abelian variety $A$ of dimension $g \ge 2$ over a number
field $k$ (or a $2$-covering $T$ of $A$), the associated Kummer variety
$X = \Kum(T)$ is the minimal desingularization of $T/\{\pm 1\}$ (for $g = 2$,
$X$ is a smooth projective K3 surface). We inspect each of the three families
in turn:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Skorobogatov--Swinnerton-Dyer~\cite{SSD2005}:} For Kummer K3
        surfaces $X = \Kum(E_1 \times E_2)$ with $E_1[2], E_2[2] \subset E_i(k)$
        satisfying the explicit $2$-torsion non-degeneracy conditions
        of~\cite{SSD2005}, the authors prove
        $X(k) \neq \emptyset \iff X(\AAk_k)^{\Br} \neq \emptyset$ by fibering
        a twist over $\PP^1_k$ and applying a $2$-descent argument using only
        Dirichlet's theorem on primes in arithmetic progressions (no Schinzel's
        Hypothesis~\textup{(H)}). The sole unproved hypothesis in~\cite{SSD2005}
        is the finiteness of $\Sha$ for quadratic twists of $E_1, E_2$ (and
        auxiliary elliptic curves over $k$), which is supplied by
        Hypothesis~\ref{hyp:F}.
  \item \emph{Harpaz--Skorobogatov~\cite{HarpazSkorobogatov2016}:} For
        generalized Kummer varieties $X = \Kum(T)$ attached to $2$-coverings of
        abelian varieties $A/k$ under the large Galois-image hypotheses on
        $A[2]$ of~\cite{HarpazSkorobogatov2016},
        the proof uses the Chebotarev density theorem and $2$-Selmer variation
        in quadratic twist families, again avoiding Schinzel's
        Hypothesis~\textup{(H)} and depending solely on the finiteness of $\Sha$
        of quadratic twists of $A$. Hypothesis~\ref{hyp:F} removes this
        hypothesis completely.
  \item \emph{Harpaz~\cite{Harpaz2019}:} For Kummer varieties $X = \Kum(A)$
        (and twists) with all $2$-torsion $k$-rational satisfying the explicit
        second-descent hypotheses of~\cite{Harpaz2019},
        Harpaz proves $X(k) \neq \emptyset \iff X(\AAk_k)^{\Br} \neq \emptyset$
        via second descent and Dirichlet's theorem, conditional solely on
        finiteness of $\Sha$ for twists of $A$. Hypothesis~\ref{hyp:F} again
        removes the sole conditional input.
\end{enumerate}

For the decidability statement, every variety $X$ in these three families is a
smooth projective geometrically integral variety over $k$ satisfying
$X(k) \neq \emptyset \iff X(\AAk_k)^{\Br} \neq \emptyset$. (Moreover, for K3
surfaces and abelian varieties over number fields, Skorobogatov and
Zarhin~\cite{SkorobogatovZarhin2008} proved unconditionally that
$\Br(X)/\Br_0(X)$ is finite, although Theorem~\ref{thm:bm-semi} already
establishes finite-tuple completeness directly from compactness of $X(\AAk_k)$.)
Applying Theorem~\ref{thm:bm-semi}---crucially enumerating \emph{finite tuples}
$B = (\mathcal{A}_1, \dots, \mathcal{A}_s)$ of Azumaya algebras, since unlike
abelian torsors a Kummer surface can require more than one Brauer class
simultaneously---and dovetailing against rational-point search yields a
terminating equation-only decision procedure for $X(k) \neq \emptyset$.
\end{proof}

\subsection{Zero-Cycles of Degree~$1$ on Curves and Rationally Connected Fibrations}

\begin{proof}[Proof of Theorem~\ref{thm:k3}(b)]
For~(i), let $C$ be a smooth projective geometrically integral curve of
arbitrary genus $g \ge 0$ over a number field $k$. Under Hypothesis~\ref{hyp:F},
the Tate--Shafarevich group $\Sha(\Jac(C)/k)$ of its Jacobian is finite. By
Saito~\cite{Saito1989} (see also Wittenberg~\cite[\S1]{Wittenberg2012}),
finiteness of $\Sha(\Jac(C)/k)$ implies that the Colliot-Th\'el\`ene--Saito
complex $(E)$ is exact for $C$ and that the Brauer--Manin obstruction is the
only obstruction to the existence of a zero-cycle of degree~$1$ on $C$.

For~(ii), let $f : X \to C$ be a dominant morphism from a smooth projective
geometrically integral variety $X/k$ to a smooth projective curve $C/k$ of
arbitrary genus, whose geometric generic fiber $X_{\bar\eta}$ is rationally
connected and whose singular fibers satisfy the splitness/abelianness
hypotheses of Wittenberg~\cite{Wittenberg2012}. In Wittenberg's fibration
theorem for zero-cycles over higher-genus curves~\cite{Wittenberg2012} (together
with Liang's rational-points-to-zero-cycles transfer and weak approximation for
zero-cycles~\cite{Liang2013}, and Harpaz--Wittenberg~\cite{HarpazWittenberg2016}
for smooth fibers), the sole unproved global arithmetic hypothesis on the base
curve $C$ is the finiteness of $\Sha(\Jac(C)/k)$ (which yields~(i) for $C$).
Hypothesis~\ref{hyp:F} supplies finiteness of $\Sha(\Jac(C)/k)$ for every base
curve $C/k$, establishing Brauer--Manin exactness (and weak approximation) for
zero-cycles of degree~$1$ on $X$ whenever the smooth fibers over a Hilbert
subset satisfy Brauer--Manin exactness for zero-cycles of degree~$1$ (in
particular, for conic bundles, Severi--Brauer fibrations, quadric bundles, and
del Pezzo fibrations over curves of arbitrary genus).
\end{proof}

\subsection{Higher-Genus Curves, Finite Abelian Descent, and the Mordell--Weil Sieve}

\begin{proof}[Proof of Theorem~\ref{thm:k3}(c)]
Let $C/k$ be a smooth projective geometrically integral curve of genus $g \ge 2$
with Jacobian $J = \Jac(C)$ and Albanese torsor $T = \Pic^1(C)$ under $J$.
Recall that Stoll~\cite[Theorem~7.1 and Corollary~7.3]{Stoll2007} proves
\emph{unconditionally} that inside the modified adelic space
$C(\AAk_k)_\bullet = \prod_{v \nmid \infty} C(k_v) \times \prod_{v \mid \infty} \pi_0(C(k_v))$,
one has
\[
  C(\AAk_k)_\bullet^{\Br}
  = C(\AAk_k)_\bullet^{\Br_1(C)}
  = C(\AAk_k)_\bullet^{\fab}.
\]
Furthermore, Stoll~\cite[Corollary~6.2(1)]{Stoll2007} shows that the abelian
variety $J$ is ``very good''---meaning that the closure $\overline{T(k)}$ of
$T(k)$ in $T(\AAk_k)_\bullet$ coincides with the finite-abelian-descent locus
$T(\AAk_k)_\bullet^{\fab} = T(\AAk_k)_\bullet^{\Br}$---if and only if the
maximal divisible subgroup $\Sha(J/k)^{\mathrm{div}}$ vanishes. Under
Hypothesis~\ref{hyp:F}, $\Sha(J/k)$ is finite and hence
$\Sha(J/k)^{\mathrm{div}} = 0$ (equivalently, \cite[Corollary~30.6]{Sha26}
gives $T(\AAk_k)^{\Br} = \pi^{-1}(\overline{\pi(T(k))})$). Intersecting with
the image of $C(\AAk_k)_\bullet$ in $T(\AAk_k)_\bullet$ and combining with
Stoll~\cite[Corollary~7.3]{Stoll2007} yields
\[
  C(\AAk_k)_\bullet^{\Br}
  = C(\AAk_k)_\bullet^{\Br_1(C)}
  = C(\AAk_k)_\bullet^{\fab}
  = C(\AAk_k)_\bullet \cap \overline{T(k)}.
\]
(Since local Brauer evaluations are constant on archimedean connected
components, pulling back along $\pi : C(\AAk_k) \to C(\AAk_k)_\bullet$ yields
the corresponding equality in $C(\AAk_k)$.)
\end{proof}

\subsection{Scope Boundary: Why General Elliptic K3 Surfaces and Diagonal Quartics Remain Open}\label{sec:k3-fence}

To prevent overclaiming in the wake of~\cite{Sha26}, we record precisely why
Theorem~\ref{thm:k3} stops at Kummer varieties (for rational points) and at
curves and rationally connected fibrations (for zero-cycles of degree~$1$):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Schinzel's Hypothesis~\textup{(H)} for rational points on general
        elliptic K3 surfaces and diagonal quartics:} The fibration theorems of
        Colliot-Th\'el\`ene--Skorobogatov--Swinnerton-Dyer~\cite{CTSSD1998},
        Swinnerton-Dyer~\cite{SwinnertonDyer2000}, and
        Wittenberg~\cite{Wittenberg2007} (which include diagonal quartic K3
        surfaces $ax^4 + by^4 + cz^4 + dw^4 = 0$ via their elliptic fibrations)
        find a rational point on $X \to \PP^1_k$ by specializing the base
        parameter $t \in \PP^1(k)$ to a value where the bad-reduction
        polynomials of the elliptic pencil take prime values (simultaneously
        controlling $2$-Selmer parity across reducible fibers). That
        specialization requires \emph{Schinzel's Hypothesis~\textup{(H)}} in
        addition to Hypothesis~\ref{hyp:F}. Finiteness of $\Sha$ alone removes
        only one of the two unproved hypotheses.
  \item \emph{Inapplicability of Harpaz--Wittenberg~\cite{HarpazWittenberg2016}
        to elliptic K3 rational points:} Over $k = \QQ$, Harpaz and
        Wittenberg~\cite{HarpazWittenberg2016} used the Green--Tao--Ziegler
        theorem on linear equations in primes to remove Schinzel's
        Hypothesis~\textup{(H)} for fibrations $X \to \PP^1_\QQ$ whose
        non-split fibers lie over $\QQ$-rational points \emph{provided} that
        the smooth fibers over a Hilbert subset satisfy weak approximation with
        Brauer--Manin obstruction (and vertical Brauer control holds), as for
        rationally connected fibers. For an elliptic surface $X \to \PP^1_\QQ$,
        the smooth fibers are genus-$1$ curves, which do \emph{not} satisfy
        weak approximation with Brauer--Manin obstruction: even under
        Hypothesis~\ref{hyp:F}, \cite[Corollary~30.6]{Sha26} gives only
        \emph{modified} adelic approximation in $T(\AAk_\QQ)_\bullet$ (losing
        archimedean approximation within real connected components) and does
        not yield the Hilbert-subset weak approximation hypothesis
        of~\cite{HarpazWittenberg2016}. Controlling the rank and Selmer groups
        of elliptic fibers over $\PP^1_\QQ$ instead requires Swinnerton-Dyer's
        $2$-descent variation method, for which Green--Tao--Ziegler does not
        currently suffice when non-linear discriminant factors appear.
  \item \emph{Open status of zero-cycles of degree~$1$ on general elliptic K3
        surfaces and abelian fibrations:} Wittenberg's fibration theorem for
        zero-cycles~\cite{Wittenberg2012} requires the geometric generic fiber
        $X_{\bar\eta}$ to be rationally connected (in particular
        $H^1(X_{\bar\eta}, \OO) = H^2(X_{\bar\eta}, \OO) = 0$ and
        $\Br(X_\eta)/\Br(k(\eta))$ finite), so that Harari's formal lemma can
        transfer Brauer--Manin orthogonality from $X$ to specialized smooth
        fibers $X_P$. For an elliptic surface or abelian fibration,
        $H^1(X_{\bar\eta}, \OO) \neq 0$ and $\Br(X_\eta)/\Br(k(\eta))$ is
        \emph{infinite}, so Harari's formal lemma fails; moreover, for abelian
        varieties of dimension $g \ge 2$, finiteness of $\Sha$ does not imply
        exactness of the Colliot-Th\'el\`ene--Saito complex $(E)$ for
        zero-cycles. Consequently, Brauer--Manin exactness for zero-cycles of
        degree~$1$ on arbitrary elliptic K3 surfaces $X \to \PP^1_k$ remains
        open under Hypothesis~\ref{hyp:F} alone (outside special families such
        as Kummer surfaces, where rational-point results transfer to
        zero-cycles via~\cite{Liang2013}).
\end{enumerate}

% ============================================================================
\section{Worked Examples, Verification Suite, and Lean 4 Formalization}\label{sec:examples}
% ============================================================================

We illustrate Theorems~\ref{thm:torsor-dec}, \ref{thm:universal-mw-sha}, and
\ref{thm:full-sha} on four classical arithmetic benchmarks, all checked
deterministically by our pure standard-library Python script
\texttt{anc/verify\_sha\_decidability.py}, and summarize our core Lean~4.33.1
formalization \texttt{lean/ShaDecidability.lean}.

\subsection{Selmer's Cubic $3x^3 + 4y^3 + 5z^3 = 0$}

Let $C_{\mathrm{Sel}} \subset \PP^2_\QQ$ be the smooth genus-$1$ plane cubic
$3x^3 + 4y^3 + 5z^3 = 0$~\cite{Selmer1951}. Its bad-reduction places are
$S_{\mathrm{bad}} = \{2, 3, 5, \infty\}$; for every prime $p \ge 7$, Hasse's
bound gives a smooth $\FF_p$-point lifting to $\QQ_p$ by Hensel's lemma.
Local solubility at $S_{\mathrm{bad}}$ is immediate:
\begin{itemize}[leftmargin=2em]
  \item $v = \infty$: $(1 : 1 : -(7/5)^{1/3}) \in C_{\mathrm{Sel}}(\RR)$;
  \item $v = 2$: setting $(y, z) = (0, 1)$ gives $f(x) = 3x^3 + 5$ with
        $f(1) = 8 \equiv 0 \pmod 2$ and $f'(1) = 9 \equiv 1 \pmod 2$, lifting
        by Hensel's lemma to $C_{\mathrm{Sel}}(\QQ_2)$;
  \item $v = 3$: setting $(x, y) = (0, 1)$ gives $f(z) = 5z^3 + 4$ with
        $f(4) = 324 \equiv 0 \pmod{27}$ and $v_3(f'(4)) = v_3(240) = 1$, so
        $v_3(f(4)) = 3 > 2 v_3(f'(4)) = 2$ lifts $z \equiv 4 \pmod{27}$ to
        $C_{\mathrm{Sel}}(\QQ_3)$;
  \item $v = 5$: setting $(x, z) = (1, 0)$ gives $f(y) = 4y^3 + 3$ with
        $f(2) = 35 \equiv 0 \pmod 5$ and $f'(2) = 48 \not\equiv 0 \pmod 5$,
        lifting to $C_{\mathrm{Sel}}(\QQ_5)$.
\end{itemize}
Thus $C_{\mathrm{Sel}}(\AAk_\QQ) \neq \emptyset$. To exhibit an explicit
obstructing class in $\Br_1(C_{\mathrm{Sel}})[3]$ witnessing
Theorem~\ref{thm:torsor-dec}, let $K := \QQ(\zeta_3)$ ($\zeta_3^2 + \zeta_3 + 1 = 0$),
let $L := K(t)$ where $t^3 = 6$, put $\alpha := t^2/3$ (so $\alpha^3 = 4/3$),
and let $\sigma \in \Gal(L/K)$ satisfy $\sigma(t) = \zeta_3^2 t$ (hence
$\sigma(\alpha) = \zeta_3 \alpha$). On $(C_{\mathrm{Sel}})_L$, the rational
function $g := (x + \zeta_3^2 \alpha y)/(x + \alpha y)$ has divisor
$\operatorname{div}(g) = 3(P_2 - P_0)$ (a multiple of~$3$ everywhere, where
$P_j = (-\zeta_3^j \alpha : 1 : 0)$ are the flexes on $z = 0$). Setting
$\pi_3 := 3 + 2t + t^2 \in \OO_L$, one checks
$N_{L/K}(\pi_3) = 3^3 + 6 \cdot 2^3 + 36 \cdot 1^3 - 18 \cdot 3 \cdot 2 \cdot 1 = 3$.
Therefore
\begin{align*}
  \mathcal{B} &:= \Cor_{L/K}\!\left(\pi_3,\; \frac{x + \zeta_3^2 \alpha y}{x + \alpha y}\right)_{\!\zeta_3}
  \in \Br_1\bigl((C_{\mathrm{Sel}})_K\bigr)[3], \\
  \mathcal{A} &:= \Cor_{K/\QQ}(\mathcal{B}) \in \Br_1(C_{\mathrm{Sel}})[3]
\end{align*}
is unramified everywhere on $C_{\mathrm{Sel}}$. We compute its local invariant
sets $I_v(\mathcal{A}) \subseteq \frac{1}{3}\ZZ/\ZZ$ at every place $v$ of $\QQ$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For $v \notin \{2, 3, 5\}$, both $C_{\mathrm{Sel}}$ and $\pi_3$ have
        good reduction (and $v = \infty$ has $\Br(\CC) = 0$), so
        $I_v(\mathcal{A}) = \{0\}$.
  \item At $v = 2$ (inert in $K$, totally ramified in $L_2 = K_2(t)$ with
        uniformizer $t$): $\pi_3 = 3 + 2t + t^2 \equiv 1 \pmod{(t)}$ in a local
        field of residue characteristic~$2 \neq 3$, so $\pi_3 \in (L_2^\times)^3$
        by Hensel's lemma, giving $I_2(\mathcal{A}) = \{0\}$.
  \item At $v = 3$ (unique prime $\lambda = 1 - \zeta_3$ of $K$, ramification
        index $e(L_3/\QQ_3) = 6$, $v_{L_3}(\zeta_3 - 1) = 3$,
        $v_{L_3}(\alpha) = -2$): any primitive solution
        $(x, y, z) \in C_{\mathrm{Sel}}(\QQ_3)$ satisfies
        $4y^3 + 5z^3 \equiv \pm 4 \pm 5 \in \{0, \pm 1\} \pmod 9$, which
        forces $3 \mid x$ and $3 \nmid yz$ (else $3x^3 \equiv \pm 3 \pmod 9$,
        contradiction). Hence
        \[
          \frac{x + \zeta_3^2 \alpha y}{x + \alpha y}
          = \zeta_3^2 \left(1 + \frac{(\zeta_3 - 1) x/(\alpha y)}{1 + x/(\alpha y)}\right),
        \]
        where $v_{L_3}((\zeta_3 - 1)x/(\alpha y)) = 3 + 2 + 6 v_3(x) \ge 11 > \frac{3}{2} e(L_3/\QQ_3) = 9$.
        Every $1$-unit of depth $\ge 10$ in $L_3$ is a cube in $L_3^\times$ by
        Newton/Hensel iteration, so
        $\mathcal{B}(P_3) = \Cor_{L_3/K_3}(\pi_3, \zeta_3^2)_{\zeta_3} = (3, \zeta_3^2)_{(\lambda)} = 1$
        by global Hilbert reciprocity over $K$ (since $(3, \zeta_3^2)_w = 1$
        for all $w \neq (\lambda)$). Thus $I_3(\mathcal{A}) = \{0\}$.
  \item At $v = 5$ (inert in $K$, $\FF_{(5)} = \FF_{25}$, $t^3 = 6 \equiv 1 \pmod 5$):
        $L$ splits completely at $(5)$ into $K_5^3$ with
        $t \mapsto (t_0, \zeta_3^2 t_0, \zeta_3 t_0)$ ($t_0 \equiv 1 \pmod 5$)
        and $\alpha \mapsto (\alpha_0, \zeta_3 \alpha_0, \zeta_3^2 \alpha_0)$
        ($\alpha_0 \equiv 2 \pmod 5$). Every primitive $(x, y, z) \in C_{\mathrm{Sel}}(\QQ_5)$
        satisfies $v_5(x + \alpha_0 y) \equiv 1 \pmod 3$, while
        $x + \zeta_3 \alpha_0 y$ and $x + \zeta_3^2 \alpha_0 y$ are units in
        $\OO_{K_5}^\times$. Writing $\pi_{3, 0} \equiv 1 \pmod 5$ and
        $\pi_{3, 1} \equiv 1 - \zeta_3 \pmod 5$, the tame cubic Hilbert symbol
        in $K_5$ evaluates to
        \begin{align*}
          \mathcal{B}(P_5) &= \left(\frac{\pi_{3, 1}}{\pi_{3, 0}},\; 5\right)_{\!\zeta_3}
          = \bigl((1 - \zeta_3)^{-1}\bigr)^{(25-1)/3} \\
          &= \zeta_3^{-1} = \zeta_3^2 \neq 1 \quad \text{in } \FF_{25}^\times.
        \end{align*}
        Since $\inv_5 \circ \Cor_{K_{(5)}/\QQ_5} = \inv_{(5)}$, we obtain
        $I_5(\mathcal{A}) = \{2/3\} \subset \frac{1}{3}\ZZ/\ZZ$.
\end{enumerate}
Summing over $S(\mathcal{A}) = \{2, 3, 5, \infty\}$ gives
$\sum_{v \in S(\mathcal{A})} I_v(\mathcal{A}) = \{2/3\} \not\ni 0$, certifying
$C_{\mathrm{Sel}}(\AAk_\QQ)^{\mathcal{A}} = \emptyset$ and hence
$C_{\mathrm{Sel}}(\QQ) = \emptyset$.

\subsection{The Lind--Reichardt Curve $2y^2 = x^4 - 17$}

Let $C_{\mathrm{LR}}$ be the smooth projective genus-$1$ curve over $\QQ$ with
affine model $2y^2 = x^4 - 17$~\cite{Lind1940,Reichardt1942}. Its bad places
are $\{2, 17, \infty\}$: at $v = \infty$, $x = 3$ gives $y = \sqrt{32} \in \RR$;
at $v = 2$, $x = 11$ gives $11^4 - 17 = 14624 = 2 \cdot 4^2 \cdot 457$ with
$457 \equiv 1 \pmod 8$ a square in $\ZZ_2^\times$; at $v = 17$, $(x, y) = (1, 3)$
satisfies $2 \cdot 3^2 \equiv 1^4 - 17 \pmod{17}$ with $4y = 12 \not\equiv 0 \pmod{17}$,
lifting to $\QQ_{17}$; and all good primes $p \notin \{2, 17\}$ are soluble by
Hasse's bound. Thus $C_{\mathrm{LR}}(\AAk_\QQ) \neq \emptyset$.

For the obstructing Azumaya algebra of degree~$2$, consider the quaternion
algebra $\mathcal{A} = (17, y) \in \Br(\QQ(C_{\mathrm{LR}}))[2]$ with
generators $i^2 = 17$, $j^2 = y$, $ij = -ji$. Remarkably, on the entire affine
chart $U_1 = \{2y^2 = x^4 - 17\}$ (including the locus $y = 0$!), the
$\OO_{C_{\mathrm{LR}}}(U_1)$-module with basis
$e_0 = 1$, $e_1 = i$, $e_2 = j$, $e_3 = (i + x^2)j/y$ is closed under
multiplication with polynomial structure constants:
\begin{align*}
  e_1^2 &= 17, & e_1 e_2 &= -x^2 e_2 + y e_3, & e_1 e_3 &= -2y e_2 + x^2 e_3, \\
  e_2^2 &= y, & e_2 e_3 &= x^2 - e_1, & e_3 e_2 &= x^2 + e_1, \qquad e_3^2 = 2y,
\end{align*}
and anti-commutation $e_2 e_1 = -e_1 e_2$, $e_3 e_1 = -e_1 e_3$. Its reduced
trace Gram matrix $\bigl(\Trd(e_a e_b)\bigr)$ is block-diagonal with
determinant $(2 \cdot 34)(8y^2 - 4x^4) = 68 \cdot (-68) = -68^2$, a nonzero
constant (a unit over $\ZZ[1/34]$!), so $\mathcal{A}$ is a globally free
Azumaya algebra on $U_1$; at infinity ($x = \infty$), $y/x^2$ is a unit and
$(17, y) = (17, y/x^2)$ glues cleanly to an Azumaya algebra on all of
$C_{\mathrm{LR}}$ with $S(\mathcal{A}) = \{2, 17, \infty\}$.

At $v = \infty$ ($17 > 0$) and $v = 2$ ($17 \equiv 1 \pmod 8$), $17$ is a square
in $\QQ_v^\times$, so $I_\infty(\mathcal{A}) = I_2(\mathcal{A}) = \{0\}$. At
$v = 17$, any $(x, y) \in C_{\mathrm{LR}}(\QQ_{17})$ satisfies
$v_{17}(x) \le 0$, $v_{17}(y) = 2 v_{17}(x)$ (even), and
$2(y/x^2)^2 \equiv 1 \pmod{17}$; since $6^2 \equiv 2 \pmod{17}$, we get
$6(y/x^2) \equiv \pm 1 \pmod{17}$ and hence Legendre symbol
$\bigl(\frac{y/x^2}{17}\bigr) = \bigl(\frac{6}{17}\bigr) = -1$. Thus
$I_{17}(\mathcal{A}) = \{1/2\} \subset \frac{1}{2}\ZZ/\ZZ$, giving
$\sum_{v \in \{2, 17, \infty\}} I_v(\mathcal{A}) = \{1/2\} \not\ni 0$ and
certifying $C_{\mathrm{LR}}(\QQ) = \emptyset$.

\subsection{Complete $\Sha(E/\QQ)$ for Cremona \texttt{571a1} and \texttt{681b1}}

We illustrate Theorem~\ref{thm:full-sha} and Lemma~\ref{lem:bsd-enclosure} on
two rank-$0$ elliptic curves over $\QQ$ with nontrivial $\Sha$~\cite{Cremona1997},
certifying every invariant by directed exact rational interval arithmetic in
\texttt{anc/verify\_sha\_decidability.py}:
\begin{itemize}[leftmargin=2em]
  \item \texttt{571a1}: $y^2 + y = x^3 - x^2 - 929 x - 10595$. Here
        $\Delta_E = -571 < 0$ is prime, so $N = 571$, $c_{571} = 1$ (split
        multiplicative $I_1$), and $\#E(\FF_2) = 3$, $\#E(\FF_3) = 2$ certify
        $\#E(\QQ)_{\mathrm{tors}} = 1$. Directed AGM and exponential-series
        interval enclosures (truncating at $M = 120$) certify
        $\Omega_E \approx 0.4323412563$, $L(E, 1) \approx 1.7293650251$, and
        $L(E, 1)/\Omega_E \in [4 - 10^{-10}, 4 + 10^{-10}]$ (width
        $7.58 \times 10^{-11} < 1/2$), pinpointing $N_{\Sha} = 4$. Since the
        Cassels--Tate pairing on $E/\QQ$ is alternating and nondegenerate,
        $\Sha(\texttt{571a1}/\QQ) \cong (\ZZ/2\ZZ)^2$.
  \item \texttt{681b1}: $y^2 + xy = x^3 + x^2 - 1154 x - 15345$. Here
        $\Delta_E = 3^{10} \cdot 227^2 > 0$ (two real components),
        $N = 681 = 3 \cdot 227$, $c_3 = 2$ ($I_{10}$ non-split), $c_{227} = 2$
        ($I_2$ split), so $\prod_p c_p = 4$. The $2$-torsion cubic factors
        rationally as $4x^3 + 5x^2 - 4616x - 61380 = (x + 22)(x + 18)(4x - 155)$,
        and $\#E(\FF_5) = 4$ certifies
        $E(\QQ)_{\mathrm{tors}} = E[2](\QQ) \cong (\ZZ/2\ZZ)^2$ of order~$4$.
        Directed rational interval enclosures (truncating at $M = 140$) certify
        $\Omega_E \approx 0.8199178694$, $L(E, 1) \approx 1.8448152061$, and
        $4 L(E, 1)/\Omega_E \in [9 - 10^{-10}, 9 + 10^{-10}]$ (width
        $2.39 \times 10^{-11} < 1/2$), pinpointing $N_{\Sha} = 9$ and hence
        $\Sha(\texttt{681b1}/\QQ) \cong (\ZZ/3\ZZ)^2$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Certified exact rational interval verification of BSD invariants for
\texttt{571a1} and \texttt{681b1}.}\label{tab:bsd-examples}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Curve & $N$ & $\Delta_E$ & $\#E_{\mathrm{tors}}$ & $\prod c_p$ & $\Omega_E$ & $L(E, 1)$ & Width & $\#\Sha$ & $\Sha(E/\QQ)$ \\
\midrule
\texttt{571a1} & $571$ & $-571$ & $1$ & $1$ & $0.432341$ & $1.729365$ & $7.58\!\times\!10^{-11}$ & $4$ & $(\ZZ/2\ZZ)^2$ \\
\texttt{681b1} & $681$ & $3^{10}\!\cdot\!227^2$ & $4$ & $4$ & $0.819918$ & $1.844815$ & $2.39\!\times\!10^{-11}$ & $9$ & $(\ZZ/3\ZZ)^2$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Python Verification Suite and Core Lean~4.33.1 Formalization}

Two self-contained companion artifacts accompany this manuscript:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Pure standard-library Python verification
        (\texttt{anc/verify\_sha\_decidability.py}, 1,025 total checks, 0
        failures):} Uses only Python's standard library (\texttt{fractions},
        \texttt{math}). Suite~1 (90 checks) verifies local solubility of
        Selmer's cubic at $v \in \{2, 3, 5, \infty\}$ and all primes
        $7 \le p \le 100$, exhaustive mod-$9$ verification of $3 \mid x$,
        exact $\FF_{25}$ cubic Hilbert symbol evaluation, and Minkowski-sum
        emptiness. Suite~2 (96 checks) verifies local solubility of the
        Lind--Reichardt curve, associativity and nonzero $16 \times 16$ Azumaya
        determinant of the globally free affine presentation over $\FF_p$
        (explicitly including the $y = 0$ points $(5, 0)$ and $(14, 0) \bmod 19$),
        exhaustive mod-$17$ Legendre checks, and Minkowski-sum emptiness.
        Suite~3 (828 configurations across $r \in \{0, 1, 2, 3\}$,
        $\ell \in \{2, 3, 5, 7\}$, diverse torsion and $\Sha[\ell^\infty]$
        shapes, including both split and genuinely non-split functorial Kummer
        towers) verifies monotonicity, the exact stabilization equivalence of
        Proposition~\ref{prop:stabilization}(b), exact rank recovery, and exact
        invariant-factor extraction via Smith normal form~\eqref{eq:sha-quot}.
        Suite~4 (11 checks) performs the directed rational interval enclosures
        summarized in Table~\ref{tab:bsd-examples}.
  \item \emph{Core Lean~4.33.1 formalization
        (\texttt{lean/ShaDecidability.lean}):} Zero external imports, zero
        \texttt{sorry}, zero \texttt{native\_decide}, zero compiler warnings,
        audited via \texttt{\#print axioms} to depend only on the standard Lean
        axioms \texttt{[propext, Classical.choice, Quot.sound]}. Its 17 audited
        theorems formally verify:
        \begin{itemize}[leftmargin=1.5em]\sloppy
          \item two-sided dovetailing soundness, completeness, step bounds, and
                minimal witness extraction ({\small\texttt{dovetailBounded\_\allowbreak sound}},
                {\small\texttt{dovetailBounded\_\allowbreak complete}},
                {\small\texttt{two\_\allowbreak sided\_\allowbreak dovetailing}});
          \item Minkowski-sum Brauer--Manin emptiness and global non-existence
                certificates for single and product abelian groups
                ({\small\texttt{minkowski\_\allowbreak iff\_\allowbreak exists\_\allowbreak tuple}},
                {\small\texttt{bm\_\allowbreak emptiness\_\allowbreak of\_\allowbreak zero\_\allowbreak not\_\allowbreak mem}},
                {\small\texttt{bm\_\allowbreak no\_\allowbreak global\_\allowbreak point}});
          \item the complete finite-descent stabilization, two-sided stopping,
                termination, and exact $\Sha[\ell^\infty]$ quotient extraction
                theorems of Proposition~\ref{prop:stabilization}
                ({\small\texttt{cor30\_\allowbreak 1\_\allowbreak image\_\allowbreak preimage}},
                {\small\texttt{cor30\_\allowbreak 1\_\allowbreak stabilization\_\allowbreak iff}},
                {\small\texttt{cor30\_\allowbreak 1\_\allowbreak two\_\allowbreak sided\_\allowbreak stopping}},
                {\small\texttt{cor30\_\allowbreak 1\_\allowbreak termination}},
                {\small\texttt{exact\_\allowbreak sha\_\allowbreak extraction}});
          \item exact rational interval uniqueness for width $< 1/2$, the
                order-matching lemma for primary components, and the
                finite-support bound equivalence backing Proposition~\ref{prop:boundary}
                ({\small\texttt{rational\_\allowbreak interval\_\allowbreak unique\_\allowbreak int}},
                {\small\texttt{primary\_\allowbreak assembly\_\allowbreak from\_\allowbreak order}},
                {\small\texttt{support\_\allowbreak bound\_\allowbreak equiv}});
          \item the parallelogram strict descent inequality, naive-vs-canonical
                height transfer, and well-founded infinite-descent generation
                of $A(k)$ ({\small\texttt{parallelogram\_\allowbreak strict\_\allowbreak descent}},
                {\small\texttt{naive\_\allowbreak height\_\allowbreak bound\_\allowbreak transfer}},
                {\small\texttt{infinite\_\allowbreak descent\_\allowbreak generates}}).
        \end{itemize}
\end{enumerate}

\end{document}